\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[paper=a4paper,textwidth=155mm,textheight=231mm,centering]{geometry}
\usepackage{microtype,xcolor}
\definecolor{inkblue}{RGB}{26,65,112}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Frobenius Reconstruction and Descent of Addition}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Mon}{Mon}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\cofib}{cofib}
\title{Frobenius Reconstruction and Descent of Addition}
\author{}
\thanks{This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM}
\date{}
\begin{document}
\begin{abstract}
On the characteristic-$p$ locus of the marked multiplicative
line, work with $\Z/\ell^a$ coefficients for a prime $\ell\ne p$.
Up to a twist from the base the cyclic cover $z^\ell=x$ on the
exterior of the unit ball extends uniquely to the complement
of $1$ with a pointing at zero. Whenever a compatible addition
exists this pointed cover is $z^\ell=1-x$. Its Frobenius
translations for a single $\ell$ determine addition on all
finite fields of constants. We reduce the descent index on
this locus to compatibility of pairs of finite lists and the
index at a single marking. Compactly supported traces give integral
constraints on the lists. We prove relative tilting on the
original base and Tate generation on the fixed cyclotomic
fibres. Together these results give a criterion for descent
in terms of rational indices, finite lists and residue
cohomology of the unit.
\end{abstract}
\maketitle

\section{The descent problem}
\label{sec:law-proofs}

Suppose $u\ne1$ is a marked $(q-1)$st root of unity in
characteristic $p$, where $q=p^n$. For a prime $\ell\mid q-1$
the equation $z^\ell=1-u$ gives
\[
             z^q/z=(1-u)^{(q-1)/\ell}\in\mu_\ell .
\]
The left side measures the translation of a cyclic torsor
by Frobenius. We will construct the torsor and its translation
from multiplication, distance and the marks. The right side
then determines the possible additions on the marks.

The geometric problem is to find one addition map $M^2\to M$
on a cover of the base $S$ of a marked metric monoid $M$,
compatible with every further pullback. Scholze--Stefanich's
Conjecture~13.7 in
\cite[Lecture XIII]{Gestalten} asks whether such a cover
always exists. Equivalently, is the forgetful map
\[
        g:\mathfrak R=
        [\mathcal M_{\mathrm{arc}}(\Z^{\mathrm{cycl}})_{\mathrm{na}}]_{\mathrm{mot}}
                \longrightarrow\Mon
\]
surjective? Write $\zeta_n$ for the mark of $1/n$ and
$U_p=\{d(1,\zeta_p)<1\}$. Theorem~\ref{thm:relative-tilt}
identifies $g$ on $U_p$ with the pullback of its restriction
to $Z_p=\{\zeta_p=1\}$. Thus on $U_p$ the existence problem
reduces to one in characteristic $p$ on the same base. The
remaining closed locus is
$Z_0=\bigcap_p\{d(1,\zeta_p)=1\}$.

We call $Z_0$ the central locus and $Z_p$ the collapsed locus at $p$.
On $Z_p$ the prime-to-$p$ roots name the nonzero elements
of the constant field of any ring lift. The exponent of the
displayed translation in the marked generator of $\mu_\ell$
is its \emph{first digit}. The list at $q$ records this digit
for every $u\in\mu_{q-1}-\{1\}$. We recover the entire
$\ell$-primary component in Section~\ref{sec:primary-kummer}.
For a finite prescription of readings the \emph{piece} is
the clopen where they all hold. A piece is nonzero if its coefficient unit
is nonzero.

The proof of the pair criterion uses only the first digits.
The primary lists give integral counting identities
(Section~\ref{sec:mon-balance}). Once each first-digit list
is individually realized, at most one pair remains to check
(Appendix~\ref{app:lists}). Appendix~\ref{app:tables} explains
why a simultaneous choice of polynomial values and their roots
on a proper cover of tuple space leaves a descent problem for
the sum. This is different from recognizing a field law on a fixed metric
set: the values chosen over tuple space must agree on every overlap.

Throughout the paper proper means $0$-proper, and
cochains over a base are relative to it. Write $e_V$
for the descent index of $g$ restricted to a locus $V$,
in the chosen coefficients. For a proper map $f$ this
index $e(f)$ is the least positive $b$ for which the
$b$-fold tensor power of
\[
        \fib(\one\longrightarrow f_*\one)\longrightarrow\one
\]
vanishes in the lowest coefficient category. We put
$e(f)=\infty$ if no such $b$ exists.

\begin{theorem}[Ground descent and the marked constants]
\label{thm:ground-summary}
The forgetful map $g$ satisfies the following assertions.
\begin{enumerate}
\item Its descent index is finite exactly when $e_{Z_0}$
is finite and the $e_{Z_p}$ have a common finite bound.
\item On $Z_p$ with $\Z/\ell^a$ coefficients, $\ell\ne p$,
the laws of local ring lifts agree on the marked constants
and descend there over the image of the ring locus.
\item Fix $\ell\ne p$. For every $q=p^n$ with $\ell\mid q-1$,
take any pair of complete first-digit lists at $q$ and
$q^\ell$ occurring together on a nonzero piece.
Require that a single marking of $\F_{q^\ell}$ realize
the larger list and that its restriction to $\F_q$
realize the smaller one. If this holds for every such
pair, then for each $a\ge1$ the index on $Z_p$ with
$\Z/\ell^a$ coefficients equals the index at one fixed
marking. A single failed pair forces infinite index at
every such depth.
\item The Tate powers generate the lowest coefficient
category under stable operations and colimits on $Z_0$
and on every fibre $d(1,\zeta_p)=\rho<1$ with $p$
inverted in coefficients on the latter.
\end{enumerate}
\end{theorem}

\section{The marked metric line and its covers}
\label{sec:metric-line}

We use the classifying description of $\Mon$ and the
$1$-affineness and $0$-properness of $g$ stated in
\cite[Lecture XIII, pp.~117--118]{Gestalten}. The classifying
conditions for the ring line are those of
\cite[Theorems 9.10 and 9.12]{Gestalten} and
\cite[Theorem D]{Aoki}. Over a test $S$ the line $M$ is a
complete separated ultrametric
commutative monoid with zero and complementary open group
of units. The markings $\Q/\Z\to M^\times$ are compatible
under powers. With $N(x)=d(x,0)$ one has
\begin{equation}\label{eq:metric-power}
 d(ax,ay)=N(a)d(x,y),\qquad
 d(x^n,y^n)=\prod_{i=0}^{n-1}d(x,\zeta_n^iy).
\end{equation}
Power maps are locally surjective. For $n$ divisible
by two distinct primes, $d(1,\zeta_n)=1$.
On $U_p$ the scalar $p$ is invertible in
coefficients. The line is cohomologically smooth,
the projective line formed by inversion is proper,
and closed inner and outer discs of positive radius
have unit cochains universally in their centres.

The following pointwise calculations are those of
\cite[Theorems 9.3 and 9.5]{Chojecki}.
On the unit sphere powers decrease distances weakly.
Generators of a given cyclic subgroup are powers of
one another and hence have equal distance from one.
If $U_p$ and $U_{p'}$ met for distinct primes, the
product mark $\zeta_p\zeta_{p'}$ would have distance
less than one from one. Thus the opens are disjoint.
For $r=d(1,\zeta_p)<1$ the $p$ lifts of $\zeta_{p^j}$
are generators of the same cyclic subgroup. Taking the
product of their distances in \eqref{eq:metric-power}
and inducting gives
\begin{equation}\label{eq:root-radius}
             d(1,\zeta_{p^j})=r^{1/p^{j-1}}\quad(j\ge1).
\end{equation}

We write $C_S(X)=f_*\one$ for a proper $f:X\to S$.
The proper maps of static objects used here are truncated,
$1$-proper and $1$-\'etale by \cite[Proposition 6.21]{Gestalten}.
We use the correspondence formalism of
\cite[Proposition 9.17]{Gestalten}, including the internal
objects $B_X=(\OO(X)/\OO(S))_1$ in $\OO(S)_2$. Proper base
change and the projection formula identify $B_{X\times_S Y}$
with $B_X\otimes B_Y$. A coefficient algebra $\Lambda$ acts
by passage to $\Lambda$-modules. In particular proper
pushforwards commute with this scalar extension by
\cite[Proposition 6.10]{Gestalten}. For perfect scalar
complexes the same comparison on unit sections follows by
finite cones and retracts.

We use the index rules of \cite[Lemmas 5.22--5.24]{Aoki}.
Pullback preserves an index bound. The bounds on an open and
its closed complement add, and those for successive maps multiply. A proper
map through which a cover factors inherits its bound.
A finite closed cover of order at most $b$ has index at
most $b$ by stratifying according to the number of members
through a point. On each stratum the exact lists give a
clopen partition on which the cover splits. For a sequential
inverse limit of proper maps of common bound $b$ over
one base the bound is $2b$. Here the pushed units form
a filtered colimit by \cite[Propositions 6.10 and 6.13]{Gestalten}.

\subsection{Filtered transport of laws}

The fibre $S\times_{\Mon}\mathfrak R$ represents additions
on $M$ over $S$. A change of multiplicative coordinates
acts on this fibre. The valuation characters of
\cite[Example 9.6]{Chojecki} give one family of such changes.

Let $G=M^\times$, $U=\{u:d(1,u)<1\}$, $Q=G/U$ and
$U_s=\{u:d(1,u)<s\}$ for $0<s\le1$.

\begin{proposition}\label{prop:filtered-transport}
The principal group is divisible, and for $n$ prime to the
exceptional prime (or all $n$ on $Z_0$) its $n$th power is an
isometric isomorphism. The square of $[n]$ on $G$ and $Q$
is Cartesian, as are the resulting compatible towers.
The torsion in $Q$ is canonically split by the prime-to-$p$
marked roots on $U_p$ and by all marked roots on $Z_0$.

A homomorphism $h:Q\to U$ trivial on fixed marks acts freely
on $\Add(M)$ by transport under $\theta_h(x)=x h([x])$,
extended by zero. A filtration-preserving automorphism of $U$
lifts over the identity of $Q$ precisely when it preserves
the extension class of $1\to U\to G\to Q\to1$ in the
category of abelian sheaves. Its lifts are a torsor under
$\Hom(Q,U)$. To retain marked principal torsion the automorphism
itself must fix those marks. For a chosen lift $\theta$, the
remaining marking constraints on a correction $h$ are
$h([b])=b/\theta(b)$ at each fixed mark $b$.
\end{proposition}
\begin{proof}
A root of $u\in U$ exists locally. The product in
\eqref{eq:metric-power} forces at least one of its marked
rotates into $U$, giving divisibility. For separated $n$th
roots all factors except the principal one have distance one,
giving the isometric power isomorphism. Given an output
$g\in G$ and a quotient input $q$ with $q^n=[g]$, choose
a lift $x$. The unique principal $n$th root of $g/x^n$ corrects
it to the unique required root. This is the Cartesian square.
Torsion in $Q$ lifts to actual torsion in $G$ by divisibility
of $U$, and the product identity detects all torsion by the
marks. The $p$-primary roots lie in $U$ on $U_p$; all other
roots lift uniquely with their given order.

The maps $\theta_h$ fix $U$ and $Q$ and preserve the norm.
At equal norms the distance is $N(x)d(1,y/x)$; the filtered
principal extension determines this reading. Thus they are
isometries with inverse $\theta_{h^{-1}}$. The extension at
zero is unique by separation: on each bounded ball the graph
is closed using equality of norms and the graph equation on
the nonzero open. Its projection is proper and has pushed
unit the unit as seen by proper base change over units and zero,
hence is an isomorphism by the cover criterion. The laws
$\theta_h^{-1}(\theta_h(x)+\theta_h(y))$ are compatible.
If a transport fixes the law it gives a ring automorphism
fixing principal units pointwise, hence fixes every element of
norm below one by subtraction from one. Choose a small unit
on a sphere cover and multiply any given input by a sufficiently
large power of it; cancellation shows the automorphism is
identity on all elements. Therefore $h=1$. The last assertion
is the pushout-extension criterion for lifting an automorphism,
and the ratio of two lifts factors through $Q$ into $U$.
All the constructions commute with base change.
\end{proof}

\begin{lemma}[Spheres and root covers]\label{lem:mon-cover}
The sphere about a variable centre at a positive radius has split
unit and is proper. The degree-$m$ power map of the closed ball
of radius $C^{1/m}$ to the one of radius $C>0$ has index at most seven.
\end{lemma}
\begin{proof}
On the projective line $P$, take the closed-cover triangle for the
inner and outer discs:
\[
 C(P)\longrightarrow\one\oplus\one
                \longrightarrow C(\{d(x,c)=s\}).
\]
To compare the restrictions work first over the universal centre
$q:M\to S$. Exhaustion by closed discs and the projection formula
give $q_*\one=\one$ and full faithfulness of $q^*$. Both evaluations
have source $q^*C_S(P)$ and target $q^*\one$. They are therefore
determined by restriction along the zero section. There the two
affine charts have unit cochains and share the section $1$, so
evaluation at zero and at infinity agree. Pullback along the
prescribed centre gives the equality. The first map in the triangle
is diagonal; the difference of the two unit components splits
the sphere unit. The discs and sphere are proper by their closed cuts.

On the unit part where the $m$ marked roots of $1$ are distinct,
the power formula and local divisibility give a cyclic torsor.
Its torsor of $m^2$th roots lifts it. Put $Q=\Z^{C_m}/\Z$.
The cube of the fibre map of the permutation unit is represented
by a class in $H^3(C_m,(Q^{\otimes3})^\vee)$. Inflation to $C_{m^2}$
uses the comparison of the periodic cyclic resolutions with factors
$1,1,m,m$ in degrees zero through three, since the long norm maps
to $m$ times the short norm. A degree-three representative killed
by the short norm therefore maps to zero modulo the generator
minus one. Descent along the lifted torsor gives index at most three.
On the disjoint collapsed loci $\zeta_p=1$ for $p\mid m$, the
$p$th power is invertible by the distance product and divisibility;
only the prime-to-$p$ part of the degree remains. Its index is again
at most three. The open--closed rule gives six on the units and
seven after including the singleton over zero.
\end{proof}

\begin{lemma}[The reduced circle and the diagonal]\label{lem:projective-trace}
For the line $M$ let $i$ be its zero section and $\omega$ its
dualizing line. Put $D_0=(i^*\omega)^{-1}$. On its projective line
$C(P)=\one\oplus D_0$, and on the unit circle the augmented
cochains are $\one\oplus V$ with $V=D_0[1]$. The power $m$
acts on $V$ by $m+\lfloor m/2\rfloor z$, where $z(z+2)=0$;
if two is invertible in coefficients then $z=0$.

More generally, on a proper projective line $X/S$ with a closed
diagonal and a section at infinity, suppose the reduced cochains
$D_0$ are invertible and the complement of a variable point has
unit cochains universally. Then the dualizing line is
$g^*D_0^{-1}$ for its structure map $g$.
\end{lemma}
\begin{proof}
Localization at zero, using $i^!\one=(i^*\omega)^{-1}$
and the opposite affine chart, gives the split projective
cochains. The two closed unit discs give the circle formula.
Proper K\"unneth identifies the product cochains. Write
$z=\mu\nu$ for reduced multiplication after reduced comultiplication
on the invertible object $V$. If inversion acts by $s$, the
antipode gives $1+s+zs=0$ and $s^2=1$. Hence $z(z+2)=0$.
Multiplication after the pair of powers $1,m$ gives the recursion
$a_{m+1}=1+(1+z)a_m$, $a_1=1$, and its solution
$a_m=m+\lfloor m/2\rfloor z$. With two invertible, the idempotent
$-z/2$ splits. On its image the reduced multiplication and
comultiplication compose to a unit, so multiplication is an
isomorphism (cancel the invertible tensor factor). Its unit gives
a reduced idempotent in the entire circle cochain algebra. Doubling
kills it. Since the doubling map covers the circle by
Lemma~\ref{lem:mon-cover}, pullback is conservative on the
associated summand of the unit. Thus that idempotent vanishes.

For the last assertion write $p_i:X^2\to X$ and let $j$ be the
complement of the diagonal. Set $C=g_*\one=\one\oplus D_0$,
with augmentation at infinity. Internal Hom into the unit
applied to the localization triangle
$j_!\one\to\one\to\Delta_*\one$, followed by $p_{1*}$,
gives the fibre sequence
\[
 p_{1*}\underline{\Hom}(\Delta_*\one,\one)
       \longrightarrow g^*C\xrightarrow{\mathrm{res}}\one_X.
\]
Here proper base change computes the middle term, and the
cochains of the complement of the variable point give the
last. The first arrow evaluates along $\one\to\Delta_*\one$.
The restriction is the identity on the constant summand,
so projection to $g^*D_0$ identifies the fibre with $g^*D_0$,
even if the restriction on the reduced summand is nonzero.
Let $L=g^*D_0^{-1}$. Tensor this equivalence by $L$ and take
the adjunct of the identity of $\one_X$ to obtain
$c:\Delta_*\one\to p_2^*L$. The trace
$g_*L=(\one\oplus D_0)\otimes D_0^{-1}\to\one$ is projection
to the second summand. In the $p_1$-fibre the composite of
the unit into $\Delta_*\one$, followed by $c$ and the
trace, is exactly this projection of the fibre inclusion
tensored by $L$. By construction it is $\operatorname{id}_{\one_X}$.

For the other integration keep the inverse twist in the
pairing. Put $H=D_0^{-1}$, $T=C\otimes H$ and write
$\tau:C\to D_0$ for projection. The map
\[
 E:T\otimes C=C\otimes H\otimes C
   \xrightarrow{1\otimes\beta_{H,C}} C\otimes C\otimes H
   \xrightarrow{\mu\otimes1} C\otimes H
   \xrightarrow{\tau\otimes1}D_0\otimes H\simeq\one
\]
uses the symmetry $\beta$. It is perfect, since
$\tau\mu:C\otimes C\to D_0$ pairs the two off-diagonal
summands by the identity and vanishes on $\one\otimes\one$.
Let $\eta:\one\to C$ be the unit. Pushing
$\one\to\Delta_*\one\xrightarrow{c}p_2^*L$ to $S$ gives
$K:\one\to C\otimes T$. The first integration says
$(1_C\otimes\mathrm{tr})K=\eta$ under $g^*\dashv g_*$.
By the diagonal projection formula the two actions of $C$
on $K$ agree. Thus in $(1_C\otimes E)(K\otimes1_C)$ we
may move multiplication by the input from the second
coordinate to the first. The remaining contraction is
$\eta$, giving
\[
 (1_C\otimes E)(K\otimes1_C)=1_C,\qquad
 (E\otimes1_T)(1_T\otimes K)=1_T .
\]
The second identity follows because the first identifies $K$
with the unique coevaluation for the perfect pairing $E$.
Precompose the second identity with $\eta\otimes1_H:H\to T$.
The result is $\eta\otimes1_H$ again. By adjunction
$\Hom_S(H,g_*L)=\Hom_X(L,L)$ this is the identity of $L$.
In this calculation the symmetry in $E$ carries the incoming
$H$ past the first copy of $C$ before integration.

We verify the adjunction internally. In the correspondence
formalism, $B_X$ is self-dual by the diagonal. Thus the kernels
from $B_X$ to itself form $\OO(X^2)_1$, with identity
$\Delta_*\one$, and those from or to the base form $\OO(X)_1$.
Composition is pullback, tensor product and proper pushforward.
The kernels for $g_*$ and $L\otimes g^*(-)$ are $\one_X$
and $L$ respectively. Take $c:\Delta_*\one\to p_2^*L$ as
unit and $\mathrm{tr}:g_*L\to\one$ as counit. Convolution
of the unit with the first kernel followed by the counit
integrates $\one\to\Delta_*\one\to p_2^*L$ in the second
variable. The composite on the other kernel tensors this
class by $p_1^*L$ and integrates the first variable. These
are precisely the two endomorphisms of $\one_X$ and $L$
computed above. This proves the triangle identities in
$\OO(S)_2$.

In particular, on arbitrary $F\in\OO(X)_1$ and $A\in\OO(S)_1$
these kernels act by
\[
 F=p_{2*}\Delta_*F\longrightarrow
 p_{2*}(p_1^*F\otimes p_2^*L)\simeq L\otimes g^*g_*F,
 \qquad
 g_*(L\otimes g^*A)\simeq g_*L\otimes A
       \xrightarrow{\mathrm{tr}\otimes1}A .
\]
The projection formula pulls $F$ and $A$ out of the respective
integrations. These internal adjunctions persist by proper
base change. Composing $g_*\dashv L\otimes g^*(-)$ with
the inverse pair of twists gives $g_*(L\otimes-)\dashv g^*$.
This supplies the two adjoints at the lowest level in
\cite[Definition 6.16]{Gestalten}. At the higher levels
\cite[Proposition 6.21]{Gestalten} identifies the two pushes.
Thus $g$ is cohomologically smooth with dualizing line $L$.
\end{proof}

\subsection{The multiplicative tilt}

Fix $p$, and on $U_p$ put $r=d(1,\zeta_p)$. Write
\[
  L=\lim_{[p]}M,\qquad q(x)=x_0,\qquad
  \epsilon=(1,\zeta_p,\zeta_{p^2},\ldots),\qquad
  d_L(x,y)=\lim_j d(x_j,y_j)^{p^j}.
\]
Lift the prime-to-$p$ markings through their finite groups
and send the $p$-primary marking to one. Retain the section
$\epsilon$.

\begin{theorem}\label{thm:relative-tilt}
This is an object of $Z_p$ over the original base and defines
a retraction $\tau_p:U_p\to Z_p$. The sheaves of compatible laws
are isomorphic:
\[
                  \Add(M)\simeq\Add_p(L).
\]
In one direction the sum is
\begin{equation}\label{eq:tilt-limit}
         (x+_L y)_j=\lim_{n\to\infty}
                         (x_{j+n}+y_{j+n})^{p^n}.
\end{equation}
The inverse is sharp descent with the cyclotomic primitive
$\xi_\epsilon=\sum_{i=0}^{p-1}[\epsilon^{1/p}]^i$.
The comparison includes $r=0$, where $q$ is an isomorphism
and the primitive ideal is $(p)$.
\end{theorem}
\begin{proof}
\emph{The line.} Work locally with $r\le r_0<1$. The inverse
limit of the projective lines under $p$th power is proper,
and its two affine charts give $\mathbf P^1(L)$. On bounded
charts $q$ covers by Lemma~\ref{lem:mon-cover} and the sequential
index estimate. For bounded input norms $C$ put
$d_j=d(x_j,y_j)^{p^j}$. The finite root product gives, for $k>j$,
\[
 d_j=\left(\prod_{a\bmod p^{k-j}}
           d_k(x,\epsilon^{p^ja}y)\right)^{1/p^{k-j}},
 \qquad
 \max(d_j,Cr^{p^{j+1}})=\max(d_k,Cr^{p^{j+1}}).
\]
The equality uses the bound $Cr^{p^{j+1}}$ for the
displacement of the rotations. This proves uniform convergence
on the bounded chart. If $d_L\le Cr_0^{p^{k+1}}$, the product
at levels $j,k$ gives
$d_j\le Cr_0^{p^j(p+(k-j)(p-1))}$: the identity factor
contributes the depth $p$ and each shell of rotations of order
$p^i$ contributes $(p-1)$ by \eqref{eq:root-radius}.
This proves separation and gives coordinatewise completeness;
the maximum equality gives convergence in the limit metric.
The power is invertible by shifting, and the other roots lift
compatibly through the bounded root covers. The similarity
and power-distance identities pass to the limit.

A positive-radius disc test in the limit is the corresponding
coordinate test for all sufficiently large $j$, by the same
maximum equality. Both closed discs have unit cochains by
proper continuity, including variable centres. Exterior
exhaustion gives the cochains of complements of points.
Since $p$ is invertible in coefficients,
Lemma~\ref{lem:projective-trace} makes the power map on the
reduced cochains invertible (for $p=2$ use $z=0$).
The limit projective line consequently has the same reduced
invertible object $D_0$. Its diagonal is closed by the metric
in one chart and $xy=1$ in opposite charts. The diagonal part
of Lemma~\ref{lem:projective-trace} supplies smoothness, and
the closed-diagonal criterion gives $1$-affineness. Thus all
the marked metric line axioms hold on the limit.

\emph{The metric of projection.} For bounded $x,y$ of norms
at most $C$ let
\[
 F_j(x,y)=\left(\prod_{a=0}^{p^j-1}
            \max(d_L(x,\epsilon^ay),Cr^{p^j})\right)^{1/p^j}.
\]
The maximum equality permits replacement of $d_L$ by $d_j$.
Before flooring the product is the projected distance.
If a factor is floored, centre the rotations there;
the identity factor contributes $r$ at coordinate $j$ and
each shell of order $p^i$ contributes $r^{p-1}$. Hence
\begin{equation}\label{eq:projected-metric}
      d(qx,qy)\le F_j(x,y)\le
                    \max(d(qx,qy),Cr^{1+j(p-1)}).
\end{equation}
These inequalities are continuous also at $r=0$.
In a complete algebraically closed nontrivially valued field
of characteristic $p$ carrying the tilted tuple,
$d_L(1,\epsilon)=r^p$. For $\epsilon\ne1$ the first Witt
digit of $\xi_\epsilon$ is $(\epsilon^{1/p}-1)^{p-1}$,
of norm $r^{p-1}$, and the image over the residue field
is $p$. Thus the ideal is primitive of degree one.
By \cite[Theorem 3.5.3 and Lemma 3.5.5]{KedlayaLiu}
the fraction field of $W(\OO_L)/(\xi_\epsilon)$ is a
complete algebraically closed untilt with that ring of
integers and $|p|=r^{p-1}$, after rescaling the norm back.
The image of $[\epsilon^{1/p}]$ has order $p$ by the
cyclotomic equation. Its successive roots give the full
tower, so sharp has precisely the $\epsilon^{\Z_p}$-orbits
as fibres. Applying \eqref{eq:projected-metric} in this field
computes its sharp distance by the same uniform limit.
At $\epsilon=1$ the ideal is $(p)$ and sharp is the identity.

\emph{A presentation over the given test.}
Suppose a law is given on $L$. Work over a test $S$ carrying
a lifted pair $x,y\in L$ bounded by $C\ge1$.
Let $A$ be the uniform completion of
\[
   \Z[X,Y,E,V]_{C,C,1,r_0^p}/(p,V-E+1).
\]
The tuple $(x,y,\epsilon,\epsilon-1)$ and its norm readings
give a point of the relative chart of $A$ in the classified
normed ring $L$. For a seminormed ring $A'$ write
$\mathcal X(A')$ for the stack defined by $[A']$ in
\cite[Definition 10.12]{Aoki} after realization in the
coefficient category of the test. The defining pushout and
Examples~10.15 and~10.18 identify the tuple chart with
the bounded polydisc cut out by the indicated equations.
Proposition~10.14 identifies tensor pushouts with fibre
products of these charts. Theorem~D gives the realization
from the chosen normed ring object, and Theorem~10.20
identifies a uniform completion with the same chart.
Thus the sections of a presentation ring give values in
the original line $L$ after pullback.

Apply \cite[Theorem 10.24]{Aoki} to the finite polydisc
before imposing the equations, and take the uniform
quotient $B$ of its light strictly totally disconnected
covering ring by their images. Proposition~10.14 compares
the quotient with the base change and Theorem~10.20
compares its completion. This is the quotient construction
in Corollary~10.25. For the actual test carrying the tuple
use the square
\[
\begin{array}{ccc}
 S'&\longrightarrow&\mathcal X(B)\\
 \downarrow&&\downarrow\\
 S&\longrightarrow&\mathcal X(A).
\end{array}
\]
Here $S'$ is the fibre product. The map on the right is proper
by \cite[Proposition 10.19]{Aoki} and proper cancellation.
Its descent property survives the change from spherical
coefficients, realization and base change by
\cite[Lemmas 5.9--5.10]{Aoki}. More explicitly, pullback to
$S'$ is conservative on $\OO(S)_2$ by
\cite[Corollary 5.5(v)]{Aoki}, applied to the realized
relative algebra. The proper map is $1$-suave by
\cite[Proposition 6.21]{Gestalten}, so
\cite[Proposition 8.10(iv)]{Gestalten} gives a cover of $S$.
In particular each element of $B$ evaluates on $S'$ in the
original line $L$. The joint polynomial norm readings factor
through the compact spectrum $\mathcal M(B)$ by
\cite[Definition 10.12]{Aoki}. Thus a closed condition on these
readings holding on the spectrum holds on the test. This
applies also to uniform limits of continuous real readings.

The characteristic-$p$ uniform Banach ring $B$ is perfect.
Its spectrum is the closed subspace of the covering spectrum
cut out by the equations, by Proposition~9.19(3) of
\cite{Aoki}; the completed residue fields at surviving points
are unchanged. For $b\in B$ and $\eta>0$, approximate the
unique $p$th root of $b$ in each completed residue field by
a fraction $a/c$ of elements of $B$, with powered error less
than $\eta/2$. This error and $|c|>0$ persist on a clopen
neighbourhood. On that idempotent summand $c$ is invertible:
Theorem~9.21 and Corollary~9.23 identify the clopens with
idempotents and detect every maximal ideal by its spectral
point. A finite disjoint clopen refinement patches these
fractions to $b_\eta\in B$. Uniformity gives
$\|b_\eta^p-b\|\le\eta$. Since
$\|u^p-v^p\|=\|u-v\|^p$, the elements converge to a
unique root in $B$.

\emph{A sharp sum in the presentation ring.}
For $v\in\mathcal M(B)$ use the preceding untilt of its
completed residue field. We construct $z\in B$ such that
\begin{equation}\label{eq:sharp-sum}
          z(v)^\sharp=x(v)^\sharp+y(v)^\sharp
              \quad(v\in\mathcal M(B)).
\end{equation}
Scale both inputs to norm strictly less than one by a power
of a topologically nilpotent unit with bounded inverse
\cite[Lemma 9.30]{Aoki}. For an integral trial solution $z$,
the condition that the sharp error be below $\eta>0$ is
open. At a point with $e=\epsilon(v)\ne1$, write
$[x]+[y]-[z]=[u]+\xi_e w$, $|u|<\eta$, in the Witt ring
of the valuation ring there. Multiply by $[e-1]$. Choose
$m$ with $r_0^{m(p-1)}<\eta|e-1|$ and approximate the first
$m$ Teichm\"uller digits of $[e-1]w$ by fractions of elements
of $B$ near the point. These approximations can have norm
strictly below one since $|e-1|<1$. After subtracting the
corresponding multiple of $\xi_\epsilon$, require each of
the first $m$ remaining digits to have norm below
$\eta|\epsilon-1|$ and retain the strict inequality
$r_0^{m(p-1)}<\eta|\epsilon-1|$. These are open conditions on
finitely many Witt operations. The last inequality bounds the
omitted tail. Dividing by $(\epsilon-1)^\sharp$ proves the
required estimate. At $e=1$ the zeroth digit gives the bound
$\max(|x+y-z|,|e-1|^{(p-1)/p})$, proving openness there too.

At each point the exact sharp sum has a representative of
norm strictly below one. Approximate it by a fraction of
elements of $B$ of norm below one with sharp error less than
$2^{-j}$. The strict inequalities persist on a clopen
neighbourhood on which the denominator is a unit. Finite
clopen patching gives an approximate lift in $B$. Given a
previous lift of sharp error less than $2^{-j}$, rotate an
exact field representative to distance less than $2^{-j}$
from the previous lift. Indeed, the minimum of
the distances in the product \eqref{eq:projected-metric}
is bounded by the geometric mean, and the cyclotomic
orbit is compact. At $e=1$ projection is the identity.
Impose this distance bound and the next sharp-error bound
on the local approximation. Patching gives a Cauchy sequence
in the uniform Banach norm. The limit satisfies
\eqref{eq:sharp-sum} by continuity of sharp at each point.
Undo the common scaling. The element $z$ evaluates on $S'$
by the presentation map and \cite[Theorem 10.20]{Aoki}.

Return $qz$. To compare two choices on an overlap, take the
uniform completion of the tensor pushout of their presentation
rings over the common tuple chart. For different lifts of the
same downstairs inputs use the product of the two tuple charts
with common marker and impose equality of the projections by
the zero cuts of \eqref{eq:projected-metric}. The maps of
charts are the indicated fibre products by
\cite[Proposition 10.14 and Theorem 10.20]{Aoki}.
At each joint spectral point embed the completed residue
fields into a common complete algebraically closed field of
characteristic $p$. Their bounded maps preserve the marker,
hence induce maps of the primitive quotients. The input sharp
values agree by the zero cuts. Equation~\eqref{eq:sharp-sum}
gives equality of the output sharp values. The same continuous
distance reading therefore vanishes on the overlap.
Separation gives descent first along $S'\to S$, then along
$q\times q$. For associativity take the product of the charts
for the three inputs and the two bracketings, equating every
intermediate output to its next input by the same cuts.
At each joint spectral point the two results agree in one
untilt. This proves associativity on the test. The identical
argument for the finite diagrams of the other ring identities,
the cyclotomic equations and $d(a,b)=N(a-b)$ gives the
compatible law. In particular at $p=2$ the sharp image of
$\epsilon^{1/2}$ is the marked sign. On the locus $r=0$
this construction returns the given characteristic-$p$ law
under $q$. There the Artin--Schreier covers are those of $L$.
Kummer covers come from divisibility, and the smooth line and
its discs are unchanged.

\emph{The inverse.} Starting downstairs, use
\eqref{eq:tilt-limit}. For unit-bounded inputs with
$\lambda=r_0^{p-1}<1$, the binomial theorem gives
$|(x+y)^p-x^p-y^p|\le\lambda$ and
$|a^p-b^p|\le\max(\lambda|a-b|,|a-b|^p)$.
The consecutive approximations at coordinate $j$ differ
by at most $C^{1/p^j}\lambda^{n+1}$ for inputs bounded
by $C\ge1$ at coordinate zero. Thus they converge uniformly.
Joint bounded polynomial presentations and their algebraically
closed residue-field evaluations verify the identities;
nested limits are checked by first fixing the outer accuracy
and then the finitely many inner coordinates. This gives
the characteristic-$p$ law. For $T^p-T-a$ on the new law use its algebraic polynomial
chart. The marked root of order four supplies $\zeta_4$
for odd $p$, and the mark of order three supplies $\zeta_6$
in characteristic two, where $X^2-X+1=X^2+X+1$.
These satisfy the cyclotomic equations by their exact orders
and the ring identities. Theorem~B of \cite{Aoki} applies: the new line is smooth
and homologically trivial by the disc and diagonal calculations,
and the absolute value makes the ring stack sutured by
Remark~4.32 of that reference. Its algebraic presentation realizes the monic degree-$p$ map.
Proposition~8.8 then gives a transfer whose normalized
composite is $p^2$. The finite map is the pullback of that
polynomial chart, so its unit splits since $p$ is invertible
in coefficients. This supplies the remaining ring
classifying condition.

For the composite starting upstairs the zeroth Witt digit
gives $d(q(x+y),qx+qy)\le Cr^{p-1}$ for inputs bounded by $C$.
Apply the inequality to their $p^{j+n}$th roots and take
$p^n$th powers. The binomial estimate makes the error vanish,
recovering the original coordinate of the upstairs sum.
For the other composite start with the law on $M$. Lift the
two inputs and take the above presentation $B$ for the newly
tilted law. We compare $qz$ with $qx+qy$ in the original
ring. A light uniform Banach ring has a countable dense subset
\cite[Definition 9.34 and proof of Proposition 9.35]{Aoki}.
The quotient and its uniform completion preserve separability.
Choose a countable dense subring $B_0\subset B$ containing
$x,y,\epsilon,z$. For each $a\in B_0$ keep the entire tower
$(a_j)$ of its image in $L$ as variables of a simultaneous
bounded presentation in $M$. Impose the zero, unit, product
and root equations, the specified cyclotomic coordinates of
$\epsilon$, the bound $N(a_j)\le\|a\|_B^{1/p^j}$ and
\[
 d\big((a+b)_j,(a_{j+n}+b_{j+n})^{p^n}\big)
       \le C_{a,b}^{1/p^j}\lambda^{n+1}
       \qquad(a,b\in B_0,\ j,n\ge0)
\]
with $C_{a,b}=\max(1,\|a\|_B,\|b\|_B)$. Here $(a+b)_j$
is the coordinate labelled by the sum in $B_0$.
All these closed conditions hold for the actual sections
by the uniform convergence estimate.

At a point of the joint spectrum take a complete algebraically
closed valued extension $K$ of the downstairs residue field,
nontrivially valued also when the given norm is trivial.
In characteristic zero this is a perfectoid field. In
characteristic $p$ use its inverse Frobenius tower. Letting
$n$ increase in the inequalities shows that the coordinate
towers define a ring map $B_0\to K^\flat$. The norm bounds
extend it continuously to $B$. Its induced seminorm is a
point $v\in\mathcal M(B)$ and the completed residue field
at $v$ embeds isometrically in $K^\flat$. The prescribed
marker sends $\xi_\epsilon$ into the sharp kernel of $K$,
including the ideal $(p)$ in characteristic $p$. Thus
\eqref{eq:sharp-sum} at this very point gives
$z_0=x_0+y_0$ in $K$.

For any positive tolerance the closed cut where this last
error is at least the tolerance misses the joint spectrum.
It already misses a finite intersection of the constraints
by compactness of the product of the bounded reading intervals.
The finite chart comparison therefore gives the same error
bound on the test. Separation and descent give equality over
the original pair. Both constructions commute with pullback,
so they are inverse on the sheaves of laws.
\end{proof}

\subsection{The central locus and the exceptional opens}

The forgetful map $g$ is proper by
\cite[Lecture XIII, p.~118]{Gestalten}.
The retraction $\tau_p:U_p\to Z_p$ sends $M$ to its
inverse tower under $p$th powers with distance
$\lim_j d(x_j,y_j)^{p^j}$. Its prime-to-$p$ marks lift
uniquely in their finite groups and its $p$-primary
marks are trivial. On $Z_p$ projection to the first
coordinate identifies this tower with $M$ since the
$p$th power is bijective there by \eqref{eq:metric-power}.

\begin{corollary}[The central and residue indices]\label{cor:ground-index}
Integrally and after change of coefficients,
\[
 e_{U_p}=e_{Z_p},\qquad
 \max\{e_{Z_0},\sup_p e_{Z_p}\}\le e_{\Mon}
                   \le e_{Z_0}+\sup_p e_{Z_p}.
\]
For a $0$-prim target $\Mon$, surjectivity of $g$
is equivalent to finiteness of $e_{Z_0}$
and a uniform finite bound for the $e_{Z_p}$.
\end{corollary}
\begin{proof}
Relative tilting (Theorem~\ref{thm:relative-tilt}) gives a Cartesian
identification
\[
 \mathfrak R\times_{\Mon}U_p\simeq
 U_p\times_{Z_p}(\mathfrak R\times_{\Mon}Z_p)
\]
via $\tau_p$. The marker is part of the tower, so this
comparison keeps the given identification of monoids.
Proper base change pulls the unit algebra on $Z_p$
back to that on $U_p$. The reverse inequality follows
by restriction along $Z_p\hookrightarrow U_p$, a section
of $\tau_p$. The $U_p$ are pairwise disjoint, so on
their union a tensor power vanishes precisely when it
vanishes with the same exponent in every component.
The open--closed index estimate with complement $Z_0$
gives the upper bound. Restriction gives both lower
bounds. Apply \cite[Proposition 6.21 and Corollary 8.16]{Gestalten}
for the last assertion.
\end{proof}

Pulling the rational cover on $Z_p$ described in
\cite[Lecture XIII]{Gestalten} back by $\tau_p$ gives
a rational cover on each $U_p$. These covers assemble
on the disjoint union. The index estimate asks for
one tensor power that vanishes on all components.

\section{Recognition and reconstruction at one radius}

Suppose two bounded outputs differing by at most $c$ are
indistinguishable. The multiplication still acts on these
classes. On the collapsed locus Frobenius transports a single
such quotient to arbitrarily high precision.

\subsection{Quotients of the bounded chart}

Let $D=D_M$ and, for $0<c<1$, put $D_c=D/\{d\le c\}$.
The representative map is proper by descent along itself
\cite[Proposition 7.9]{Gestalten}. Its self-pullback is
the family of closed radius-$c$ balls, so its pushed unit
is the unit by proper base change and descent.
Finite products of spaces of representatives over a
common test have unit cochains by base change. Their countable
proper limit still has unit cochains. Consequently compatible
classes in a decreasing sequence of such quotients have simultaneous
Cauchy representatives on a cover, and completeness and separation
identify their limit on overlaps. We obtain
\begin{equation}\label{eq:precision-tower}
                         D\simeq\lim_i D_{c_i}
                          \qquad(c_i\downarrow0).
\end{equation}

\begin{theorem}[Frobenius at one precision]\label{thm:collapsed-precision}
On $Z_p$, compatible laws on $M$ correspond to characteristic-$p$
ring laws on $D_c$ extending its given multiplication and marking
and satisfying
\[
            \max(N(x-y),c)=\max(d(x,y),c)
\]
for bounded representatives of the quotient operations. This is
an equivalence over the given base.
\end{theorem}
\begin{proof}
The $p$th-power map $F$ is invertible by the collapsed distance
identity and local divisibility. It takes the relation of radius
$c$ to that of radius $c^p$. Thus
$D\simeq\lim_F D_c$ by the maps $x\mapsto [F^{-j}x]_c$,
using \eqref{eq:precision-tower}. In the proposed quotient law
$F$ is a ring map, so the limit has a ring law. Raising the floored
metric identity at stage $j$ to $p^j$ gives the same identity at
radius $c^{p^j}$. Let $j$ increase. For general inputs of bounded
norm choose a small unit $t$ on a sphere cover and use
$t^{-1}(tx+ty)$. Multiplying by the product of two possible scalings
compares their outputs by distributivity. Common scalings verify
the field operations, metric and given markings. The original
disc and smoothness conditions persist, and Kummer covers follow
from divisibility. The Artin--Schreier transfer is invertible
in coefficients as in Theorem~\ref{thm:relative-tilt}. Conversely
the ball at zero of radius $c$ is an ideal under a compatible
law, and forming its quotient and taking the above inverse limit
are inverse.
\end{proof}

\begin{theorem}[Three translation identities]\label{thm:quotient-translations}
On $Z_p$ a compatible law exists over a base exactly when for one
$c\in(0,1)$ there is a map $T:D_c^2\to D_c$ with
\begin{equation}\label{eq:three-translations}
 T_a(0)=a,\qquad T_aT_b=T_bT_a,\qquad
                   zT_a(x)=T_{za}(zx).
\end{equation}
All variables here are bounded classes. These identities give
a characteristic-$p$ quotient law at radius $c^{1-1/p}$,
a sharp coarsening.
\end{theorem}
\begin{proof}
Set $a+x=T_a(x)$. Commutation at zero gives symmetry and
identity at zero; commuting with $T_x$ in $T_xT_a(b)$
gives associativity. The third equation gives distributivity.
For $c\le h<1$ choose a unit $z$ of norm $c/h$ on a sphere
cover. Two classes have equal image at $h$ exactly when their
products by $z$ agree at $c$. The third identity proves that
this coarser relation is additive and hence the operation descends.

In the resulting semiring the sum of the six powers of $\zeta_6$
is fixed by multiplication by $\zeta_6$. The distance
$d(1,\zeta_6)=1$ forces this sum to be zero in the quotient.
The last five powers give an inverse of one and therefore
inverses of all elements. For odd $p$ the same argument with
$1+\zeta_2$ identifies the sign at every coarser radius.

Take an element $t$ of norm $c^{1/p}$ on a sphere cover.
In the ring at $c$ we have $t^p=0$. At radius $c^{1/p}$ the class of $t$ is zero. A representative $w$ of
$1+t$ therefore has $d(w,1)\le c^{1/p}$, so collapse gives $w^p=1$
at radius $c$. The binomial identity implies
\[
            0=pt\left(1+\sum_{j=2}^{p-1}
                           \frac{\binom pj}{p}t^{j-1}\right).
\]
The parenthesis is a unit since $t$ is nilpotent. Thus $pt=0$
and a representative of $p$ has norm at most $c^{1-1/p}$.
At that coarser radius the law has characteristic $p$, sign
$\zeta_2$ (also at two), and the floored metric identity:
the difference vanishes precisely where the two classes
coincide at every coarser radius. Scaling by small units
permits the same test for all radii between $c^{1-1/p}$ and
one and gives the stated floored equality. The separated
marks retain their cyclotomic relations. Apply
Theorem~\ref{thm:collapsed-precision}.

For sharpness work on the motivic ring test of the field
$\C_p$ with fixed norm, with coefficients away from $p$.
It is nonzero, for example by the prime-to-$p$ torsion
comparison of \cite[Proposition 1.5]{BerkovichLectures}.
On its relative tilt put $c=|p|^{p/(p-1)}=r^p$.
The maximum equality at $j=0$ in Theorem~\ref{thm:relative-tilt}
gives $\max(d_L,c)=\max(d(qx,qy),c)$ on bounded inputs.
Since $q$ covers, the radius-$c$ quotient monoids are
isomorphic. Transfer the downstairs quotient ring law along
this isomorphism. Its integer $p$ has norm
$|p|=c^{1-1/p}$ and survives at every smaller radius.
Rescaling the initial norm gives any $c\in(0,1)$.
\end{proof}

\subsection{A quotient along norm rescaling}

Let $Y$ be a base covered by $0$-prim tests with a lift
$a:(0,1]\times Y\to Y$ of norm rescaling $d\mapsto d^s$,
with the marked monoid identified and the identification at
$s=1$ the identity.

\begin{theorem}\label{thm:rescaling-quotient}
On such a base, compatible laws are in bijection with maps
$T:D_c^2\to D_c$ at any one fixed $0<c<1$ satisfying
\eqref{eq:three-translations}. The lift need not satisfy
any further action identities.
\end{theorem}
\begin{proof}
The identities first give a semiring operation. Pull it back
by the lift to every radius $r_s=c^{1/s}$. The relation
$[w]_s=[x]_s+_s[y]_s$ on representatives is closed by the
quotient description and the ultrametric inequality. It covers
every input, and fibres have diameter at most $r_s$.
For any compact positive parameter interval $[t,b]$ and
$q>r_b$, the closed locus of pairs of outputs for the same
inputs at scales $s,s'$, with distance at least $q$, misses
$s=s'$. On a $0$-prim test pull the scale parameters to
profinite covers of the compact interval. The bad locus
is then $0$-prim by properness of the closed disc and the
closed cuts, and lies in the increasing union of
$|s-s'|>1/n$. By \cite[Proposition 13.2]{Gestalten}
one such open suffices. Subdivide the interval finitely so
successive scales are closer than $1/n$ and choose output
representatives. The ultrametric inequality bounds the
distance between the endpoint outputs by $q$, independently
of the number of subdivisions. Let $q$ decrease to $r_b$.
This proves compatibility of reductions at rational scales.
Using \eqref{eq:precision-tower} at dyadic scales gives a
semiring on $D$ reducing to each such law.

As in the collapsed argument, the sum of the six powers of
$\zeta_6$ is fixed by that root. Similarity forces it to be
zero, so the semiring has additive inverses. If $u$ is the
inverse of one, then $u^2=1$. Writing $\epsilon=\zeta_2$,
we have $\epsilon(1+\epsilon)=1+\epsilon$. On the open
$d(u,\epsilon)>0$ the sum $1+\epsilon$ is nonzero and
therefore $\epsilon=1$ there. But the power identity gives
$0=d(u^2,1)=d(u,1)d(u,\epsilon)$, making this open empty.
Thus the sign is the marked sign.

In the quotients, $N(x+y)\le r_s$ if and only if
$d(x,\epsilon y)\le r_s$. The rational scale radii are
dense in $(0,c]$. Scaling both inputs by a small unit of
norm below $c$ places both quantities in this interval.
The closed cuts determine their values; cancel the scale
by similarity. This gives the full metric. For unbounded inputs choose a common
small unit $t$ on a sphere cover and use $t^{-1}(tx+ty)$. Distributivity
compares two such scales after multiplying by their product, so the
output descends. Common scales verify the ring identities on
the whole line. The sign and separated root factors give the
cyclotomic equations, and divisibility supplies the Kummer
covers. On each characteristic-$p$ locus apply the
Artin--Schreier transfer of Theorem~\ref{thm:relative-tilt}.
The metric, discs and smooth line are the given ones.
Conversely an existing law is pulled back unchanged in scale:
the same closed-graph argument applied to its full graph has
diameter zero at equal scales, and the bound $q$ can be
arbitrarily small. Its value at $s=1$ is the original one.
Thus reduction to $D_c$ determines all its smaller-radius
reductions. This proves injectivity as well.
\end{proof}

\section{Frobenius on the punctured line}
\label{sec:punctured-frob}

Fix a prime $\ell$ and put $\Lambda_a=\Z/\ell^a$,
$k=\F_\ell$. We work over $S=Z_p$ with $\ell\ne p$,
or over $S=Z_0$ when Frobenius is omitted. Base change
to the indicated coefficients is understood. Write
$C(V,L)$ for relative cochains over $S$, write $C(V)$
for unit coefficients, and put
\[
 H^i(S;\Lambda_a)=
 \Hom_{\OO(S)_1}(\one,\one[i]),\qquad
 D=\fib(C(P)\xrightarrow{\infty^*}\one),\quad P=\mathbf P^1(M).
\]
We seek to read $1-x$ at a mark without
having chosen a subtraction on $M$. The exterior of
the unit ball supplies the root covers of $x$. We
extend these across zero and normalize them there.

\begin{lemma}[The exterior and the circle]\label{lem:outer-circle}
Put $W=M-\{1\}$, $A=\{N>1\}$ and $G=\{N=1\}$.
Restriction from $W$ to $A$ induces a symmetric monoidal
equivalence of the thick subcategories generated by
the respective units. The same holds for pullback from
the base to the open unit disc. At every finite depth
the markings give
\begin{equation}\label{eq:mon-kummer}
 \one\otimes_{\Lambda_a}
       \operatorname{colim}_b C^*(B(\Z/\ell^b),\Lambda_a)
     \simeq C(G),\qquad D\simeq\one[-2].
\end{equation}
The first comparison is one of augmented algebras,
and the transitions are inflation.
\end{lemma}
\begin{proof}
Cover $P-\{1\}$ by $W$ and $A\cup\{\infty\}$.
The total and the second open have unit cochains by
exhaustion by outer discs and by inversion respectively.
The intersection is $A$. The cover square therefore
identifies the cochains of $W$ and $A$. Applying sections
gives the comparison of unit endomorphisms. Closure under
shifts, cones and retracts in each variable proves full
faithfulness, and the image contains the generator.
Use the inner disc exhaustion for the second assertion.
Replacing $1$ by $0$ identifies the cochains of $M^\times$
with those of $A$. Comparing the two affine charts of
$P$ with its two closed unit discs gives the cochain
equivalence by restriction from $M^\times$ to $G$.

By Lemma~\ref{lem:projective-trace}, $C(G)=\one\oplus D[1]$. On the reduced line the
$\ell$-power acts nilpotently modulo $\ell$: for odd
$\ell$ the doubling argument kills the summand $z=-2$,
and for $\ell=2$ one has $z^2=0$ modulo two. Hence the
colimit of the power pullbacks is the unit at every
depth, by the finite coefficient filtration.

The $\ell^b$-power map on $G$ is a torsor by
Section~\ref{sec:metric-line}, since the rotations are
separated. For its function algebra $V_b$ and marked
deck generator $\gamma$ there is a triangle on $G$
\[
 \one\longrightarrow\fib(V_b\xrightarrow{\gamma-1}V_b)
                         \longrightarrow\one[-1].
\]
In the two-term permutation complex the kernel is the
constant line and the cokernel is identified by summation.
Quotienting by the kernel gives the last arrow, equivariantly.
The transition on the first line is identity and on
the last is multiplication by $\ell$. On pushing to $S$
and taking colimits, the middle term becomes
$\fib(\one\xrightarrow{0}\one)$, since each pushed
$V_b$ is the cochain of the covering circle. The map
to its degree-zero copy is evaluation at the marked
identity. This identifies the reduced line.

For the algebra map in \eqref{eq:mon-kummer} use the
classifying maps of the torsors. On the descent nerve
take constants on the covering space in each group
cochain. Compare the preceding triangles with the
same triangles of permutation modules after derived
group invariants and scalar extension. The coinduced
entries on the group side have invariants $\Lambda_a$
in degree zero. Their comparisons are the constant
inclusions just computed. Both third terms disappear
in the colimit because their transitions contain the
factor $\ell$. This proves the equivalence. The
continuous cochains on the left have underlying complex
$\Lambda_a\oplus\Lambda_a[-1]$, by the resolution of
the augmentation of $\Lambda_a[[\Z_\ell]]$ by generator
minus one. Power $q$ acts by $q$ on the reduced part,
by its action on the marked covers. All constructions
commute with base change.
\end{proof}

\begin{lemma}[Pointed extension]\label{lem:pointed-kummer}
For $m=\ell^b$ there is a pointed cyclic torsor $K_b$
on $W$, trivialized at zero, whose restriction to $A$
is the torsor $z^m=x$ up to a ground torsor. It is
unique up to unique pointed isomorphism. The towers
and their reductions in coefficient depth agree.
On $Z_p$ they have pointed transport over $x\mapsto x^p$
acting on the deck group by multiplication by $p$.
\end{lemma}
\begin{proof}
Use the function algebra of the root cover. At depth
one its augmentation filtration as a regular representation
has constant successive quotients. At general depth let
$z=\gamma-1$ on this representation. Then $z^m$ is
divisible by $\ell$ and $z^{ma}=0$. The cone of $z$
is built from its kernel and cokernel lines by the
two-term calculation above. Iterating the triangle of
a composite gives the cone of $z^{ma}$, which contains
the original module as a retract. Thus the descended
algebra lies in the thick subcategory in the lemma
at every depth.

The thick subcategories of Lemma~\ref{lem:outer-circle}
are tensor-closed, and restriction is symmetric monoidal.
The equivalence thus transports the commutative algebra
together with its deck action as a functor from the cyclic
groupoid to commutative algebras. The tower transitions and
coefficient reductions are maps of these structured diagrams;
full faithfulness transports their coherences. For the
transported algebra $B$ take its relative $0$-affine
spectrum. The thick construction of its module and the
simplicial free commutative algebra resolution give a countable
presentation. Hence the spectrum is $0$-proper and eventually
suave by \cite[Propositions 6.13 and 6.21]{Gestalten}.
The identity $B\otimes B\simeq\prod_{\Z/m}B$ identifies
its fibre square with its deck translates. The unit fibre
map has null tensor cube on the exterior by inflation to
the $m^2$-power cover as in Lemma~\ref{lem:mon-cover}.
Full faithfulness transports this relation, so the
spectrum covers $W$ by \cite[Corollary 8.15]{Gestalten}.
It is therefore a cyclic torsor. A finite torsor becomes
a finite constant set on its own cover and is $0$-affine
by \cite[Proposition 7.9]{Gestalten}. Thus the identification
of function algebras on $A$ recovers the given geometric
root torsor there.
Denote the extended torsor by $T_b$. Use contracted
products in additive notation and set
\[
               K_b=T_b-\operatorname{pr}^*0^*T_b .
\]
An isomorphism on $A$ including a ground factor lifts
on $W$ by full faithfulness on the structured algebras.
Evaluation at zero cancels that factor. Pointed
automorphisms are trivial: a deck translation is given
by a finite partition, and evaluation at zero detects
partitions. Indeed by \eqref{eq:mon-kummer} the
degree-zero ring on $W$ is a square-zero extension of
the base ring by the degree $-1$ group, since the
circle generator squares to zero. Idempotents therefore
come from the base. This works over every base change.
The normalized inner restriction is trivial by the
open-disc equivalence. The transport $z\mapsto z^p$
on $A$ extends with its deck action and normalizes at
zero. Uniqueness gives all the compatibilities.
\end{proof}

Over $Z_p$ put $q=p^n$, $N_q=q-1$. If $\ell\mid N_q$ and
$1\ne u\in\mu_{N_q}$, the $n$th transport on $K_1(u)$
is a translation. Denote its marked exponent by
$c_{q,u}\in H^0(S;k)$. The exponent is independent
of a local origin, so is a finite partition with
$c_{q,u}^{\ell}=c_{q,u}$. Its value-$v$ idempotent
is $1-(c_{q,u}-v)^{\ell-1}$. On a ring lift with
marking $\iota$ of the prime-to-$p$ roots,
\begin{equation}\label{eq:mark-reading}
       \iota(\zeta_\ell)^{c_{q,u}}=
                         (1-\iota(u))^{N_q/\ell}.
\end{equation}
Indeed the torsor of roots of $1-x$ has the required
pointing. On $A$ write $1-x=(-1)x(1-x^{-1})$.
For every $m=\ell^b$ the last factor has a unique
principal $m$th root:
the product of the distances to the marked rotations
is below one and the rotations have separation one.
The choice is preserved by transport. The sign is a
ground factor, so the pointed extension identifies the
torsors. Transport of a root over $u$ now gives the formula.

Equivalently the first digit can be read in degree
one. Write $C_Y$ here for absolute $k$-cochains and
$(C_Y)_F$ for the homotopy equalizer of identity and
pullback by $F(x)=x^q$. On the ground use $F=1$.
Evaluation at zero splits the constants. Exactness
of the equalizer on complexes and the open-cover
comparison of Lemma~\ref{lem:outer-circle} give
\[
 \ker\big(H^1((C_W)_F)\xrightarrow{0^*}H^1((C_S)_1)\big)
  \simeq H^1\big(\cofib((C_S)_1\to(C_A)_F)\big).
\]
The exterior Kummer character with transport therefore
has a unique normalized lift. This is the character of
$K_1$ by the pointing. At $u$ its value lies in
$H^1((C_S)_1)=H^1(S;k)\oplus H^0(S;k)$.
The second component is $c_{q,u}$: the torsor with
transport is the contracted sum of its underlying
torsor with identity transport and the trivial torsor
with the specified deck translation.

\paragraph{Field tests.}
For a countable trivially valued field $K$ we use its
motivic chart with named constants. Concretely, present
$K$ by adjoining bounded constants and imposing their
ring relations. Inverses are among the constants, so every
nonzero one has norm one. The chart is the countable
proper limit of finite presentations by
\cite[Propositions 10.14, 10.19 and Theorem 10.20]{Aoki}.
It carries the universal ring with these constants.

We will use the natural comparison from unit sections on
this chart to unit sections in $D_{\rm mot}(K)$. Indeed,
over the base motivic chart of $\Z$, write $h_i$ for the
finite presentations and $h$ for their limit. Proper
continuity gives $h_*\one=\operatorname{colim}_i h_{i,*}\one$
in the base category. Each actual map
$\mathcal M_{\rm arc}(K)\to\mathcal M_{\rm arc}(A_i)$
to a finite presentation gives, by pullback of motives
and adjunction, a compatible algebra map from $h_{i,*}\one$
to the motivic pushforward of $\one$ from $K$. Take their
colimit and then sections. This comparison respects scalar
reduction and the pullbacks of finite Kummer covers.
At prime-to-characteristic torsion we use the \'etale
comparison of \cite[Corollary 6.6 and Theorems 6.7 and 7.1]{BerkovichLectures}.
Cancellation passes the comparison from effective to stable
motives since the Tate twist becomes the invertible roots of
unity sheaf.
For an algebraically closed $K$ the scalar map identifies
the finite-coefficient unit sections in $D_{\rm mot}(K)$
with $\Lambda_a$ by
\cite[Theorem 11.1]{BerkovichLectures} at weight zero.
Indeed taking the cone of $\ell^a$ recovers the finite
reduction from the prime-to-characteristic completion.
In particular these charts have nonzero coefficient unit.

At the centre the character of $K_1(u)$ gives a class in
$H^1(Z_0;k)$ for every nonidentity mark. Its reading over
the trivially valued $\Q^{\mathrm{cycl}}$ is the \'etale
Kummer class of $1-u$, by the exterior factorization above.
The image has infinite dimension.
For odd $\ell$ multiply $1-u$ over nonidentity roots of
each prime order $r$ to obtain $r$. A nontrivial product
of distinct primes with exponents between $1$ and
$\ell-1$ has a positive real $\ell$th root of degree
$\ell$ by the valuation denominator. Its real field
misses the nonreal conjugates and cannot be a subfield
of an abelian extension. For $\ell=2$ take odd primes
$r$ and the real numbers
$(\zeta_{2r}-\zeta_{2r}^{-1})/i$. They represent
$1-\zeta_r$ up to roots of unity, which are squares.
A nonzero real square in the cyclotomic field has
constant sign under all embeddings since complex
conjugation is central. Inverting one chosen
$\zeta_{2r}$ while fixing $i$ and the other roots in
a finite list reverses the sign of the product. This
proves independence also at two.

\section{Primary Kummer readings}
\label{sec:primary-kummer}

On $Z_p$ write $\Gamma=(\Q/\Z)_{p'}$ multiplicatively
and write $\pi_\ell:\Gamma\to\Q_\ell/\Z_\ell$ for the
primary projection, sending $\zeta_{\ell^b}$ to
$1/\ell^b$. Write $\epsilon=\zeta_2$.
The order of the deck group can grow while the
coefficient field stays $k$.

\begin{theorem}\label{thm:primary-reading}
For every $1\ne u\in\Gamma$ there is a canonical
locally constant reading $D_\ell(u)\in\Q_\ell/\Z_\ell$.
For $u^{N_q}=1$ it satisfies the first two lines below.
The last line holds for $(d,p)=1$ and $u^d\ne1$.
\begin{align}
 N_q D_\ell(u)&=0,\qquad D_\ell(u^p)=pD_\ell(u),\notag\\
 D_\ell(u^{-1})&=D_\ell(u)-\pi_\ell(u)+\pi_\ell(\epsilon),
                   \label{eq:primary-inversion}\\
 D_\ell(u^d)&=\sum_{\eta^d=1} D_\ell(\eta u).
                   \label{eq:primary-distribution}
\end{align}
On a ring lift its value is
$\pi_\ell(\iota^{-1}(1-\iota(u)))$.
For $b=v_\ell(N_q)>0$ set
$A_q(u)=N_q\widetilde D_\ell(u)\bmod\ell^b$ using
any lift to $\Q_\ell$. This has first digit $c_{q,u}$.
For $Q=q^j$, restriction from the larger list gives
\begin{equation}\label{eq:primary-inclusion}
       A_Q(u)=(N_Q/N_q)A_q(u)\pmod{\ell^{v_\ell(N_Q)}} .
\end{equation}
The multiplier embeds the smaller cyclic group into
the larger one, including when $\ell\mid j$.
\end{theorem}
\begin{proof}
After choosing an origin at any level $b'$ the
$q$-transport is $z\mapsto qz+t$ in additive deck
coordinates. Changing origin changes $t$ by a multiple
of $N_q$. At $b=v_\ell(N_q)$ the translation is thus
intrinsic. Define $D_\ell(u)=\widetilde t/N_q$ modulo
$\Z_\ell$ at that depth, taking zero for $b=0$.
Choose an origin at depth $v_\ell(N_Q)$ and reduce it
to compute both readings. Iteration multiplies $t$
by $1+q+\cdots+q^{j-1}=N_Q/N_q$. This proves
independence of $q$ by common multiples and gives
\eqref{eq:primary-inclusion} by the valuation of the
multiplier. The $p$-transport multiplies translations
by $p$. On a field, writing $1-\iota(u)=\iota(\zeta_{N_q})^i$
gives $t=i\bmod\ell^b$ by the calculation of
\eqref{eq:mark-reading}.

Let $B_b(x)$ denote the ordinary root torsor of $x$
on $M^\times$. On $P-\{0,1,\infty\}$ take
\[
             K_b(1/x)-K_b(x)+B_b(x).
\]
On $A$ this comes from the ground, by inner triviality
and the exterior description. Inversion negates it, so
on $0<N(x)<1$ it also comes from the ground. Extend
the latter factor across zero. The resulting torsor on
$W$ comes from the ground by exterior full faithfulness.
All these operations retain transport. At odd $p$
evaluation at $\epsilon$ gives $B_b(\epsilon)$. At
$p=2$ the ground class on the common domain is killed
by two by inversion, and $m=\ell^b$ is odd. Reading
the translations gives \eqref{eq:primary-inversion}.

For $y\ne0,1$ sum $K_b(x)$ over the roots $x^d=y$
by contracted product, descending by permutation from
the separated root cover. On the punctured inner disc
the normalized trivializations extend this sum across
zero. On $A$ multiplication of roots identifies the
sum with the Kummer torsor of $\epsilon^{d-1}y$ up to
a ground factor, since the product of the $d$ roots
is $\epsilon^{d-1}y$. Pointing therefore identifies
the sum with $K_b(y)$. Frobenius permutes the factors
by $\eta\mapsto\eta^p$, so this is an identity with
transport. Choose $q$ fixing all roots involved and
read the translations to obtain
\eqref{eq:primary-distribution}.
\end{proof}

The first digit alone satisfies
$c_{q^j,u}=j c_{q,u}$. There is another way to recover
part of a lost digit. Suppose $\ell\mid N_q$ and set
$Q=q^\ell$, $b'=v_\ell(N_Q)$. Let the order of
$u\in\mu_{N_q}$ have $\ell$-part $\ell^s>1$. Take $d=\ell^{b'-s}$.
Every $d$th root $v$ of $u$ has the same prime-to-$\ell$
order as $u$ and primary order $\ell^{b'}$. These roots
belong to $\mu_{N_Q}$ and none belongs to $\mu_{N_q}$.
Their $q$-orbits have length $\ell$. Distribution on
these orbits gives
\begin{equation}\label{eq:primary-transfer}
 D_\ell(u)=\frac{N_Q}{N_q}\sum_{[v]}D_\ell(v),\qquad
                  c_{q,u}=\sum_{[v]}c_{Q,v}.
\end{equation}
This includes $q\equiv3\bmod4$ at two, where $d$ can
exceed two.

\begin{proposition}[Differences on the centre]\label{prop:mon-steinberg}
On $Z_0$ the open $d(x,y)>0$ carries a tower of
torsors specializing on every ring lift to the roots
of $x-y$. Scaling the pair by a unit $z$ adds the
ordinary Kummer torsor $B_b(z)$. On $V=M-\{0,1\}$
the marked characters satisfy
\[
           [B_b(x)]\smile[K_b(x)]=0
                    \quad\text{in }H^2(V;\Z/\ell^b).
\]
\end{proposition}
\begin{proof}
Use the two expressions
\[
   B_b(x)+K_b(y/x)\quad(N(x)>0),\qquad
   B_b(\epsilon y)+K_b(x/y)\quad(N(y)>0).
\]
The two opens cover. On their overlap the inversion
argument of Theorem~\ref{thm:primary-reading}, omitting
Frobenius, identifies
$K_b(1/t)-K_b(t)+B_b(t)$ with $B_b(\epsilon)$.
Use the cancellation at $t=\epsilon$ and the square
trivialization of $2B_b(\epsilon)$. This gives the
gluing, which agrees with multiplication of the
ordinary roots on a ring lift by this normalization.
Scaling follows on either open.

For uniqueness let $U_0,U_1$ be the two punctured
open unit discs at zero and one. Restriction from
$M-\{i\}$ to $U_i$ is an equivalence on cochains by
adjoining the full disc. The cover of $M$ by the two
complements gives a split injection from base cochains
to their sum, with cofibre $C(V)$, since both opens
have sections. Hence every class on $V$ is a difference
of two classes on the complements. On $U_i$ the
opposite class is constant by disc contractibility.
A class vanishing on both $U_i$ therefore comes from
the base and is zero by the section splitting. Likewise
a class restricting to base classes on both comes from
the base. This applies to every idempotent by
\eqref{eq:mon-kummer}, proving uniqueness of the
normalized gluing and compatibility in $b$.
Finally $K_b$ is trivial on the disc at zero and
$B_b$ has the unique principal section on the disc
at one. The product vanishes on both punctured
discs and hence on $V$.
\end{proof}

\section{Reconstruction of the marked constant field}
\label{sec:constant-field}

Choose a reference marking of $\overline{\F}_p^\times$.
The space of induced field tables on $\Gamma\cup\{0\}$
is the profinite space
\[
       X=H/\overline{\langle p\rangle},\qquad
       H=\prod_{r\ {\rm prime},\,r\ne p}\Z_r^\times .
\]
Indeed two choices give the same sum exactly when the
change of marking is a compatible family of Frobenius
automorphisms on the finite subfields.

\begin{lemma}[Separation at one coefficient prime]\label{lem:field-separation}
Suppose $\ell\mid q-1$. The first digits at all
$u\in\mu_{q-1}-\{1\}$ determine the marked field
addition on $\F_q$ whenever the list is realized.
\end{lemma}
\begin{proof}
Let $h(x)=x^a$ be a change of marking, extended by
$h(0)=0$, with $(a,q-1)=1$. Set $m=(q-1)/\ell$.
Equality of the readings says
$(1-h(x))^m=h((1-x)^m)$, including the change of
generator of $\mu_\ell$. Multiplication by $h(y)^m$
and the zero case give
\[
              (h(x)-h(y))^m=h((x-y)^m).
\]
Thus $g_t=h(x\mapsto x+t)h^{-1}$ preserves the
$m$th power of every difference. Since $m$ is a
proper divisor of $q-1$, the Carlitz--McConnel theorem
in \cite[Theorem 1]{BruenLevinger} gives
$g_t(z)=b_t+d_tz^{p^{j_t}}$. Projection to
$\Z/n$ makes $j_t$ additive. Conjugation by the
scalar $h(s)$ takes $g_t$ to $g_{st}$, so $j_t$ is
constant for $t\ne0$. Taking two nonzero elements
with nonzero sum forces this constant to vanish
since $q>2$. Now $d_t$ is a character from a $p$-group
to $\F_q^\times$, hence trivial. Evaluation at zero
gives $b_t=h(t)$. Thus $h$ is additive and is a
Frobenius power.
\end{proof}

\begin{theorem}[Descent of the constants]\label{thm:constant-descent}
Over the image of the ring locus at each depth
$\Lambda_a$, the restrictions of all compatible laws
to the marks and zero agree and descend to a field
table. In $H^0(Z_p;k)$ the algebra generated by the
first digits admits a split surjection onto $C(X,k)$,
the locally constant functions on $X$. In particular
$H^0(Z_p;k)\ne k$.
\end{theorem}
\begin{proof}
On the ring side $\Phi_p(1)=p$ gives characteristic
$p$. The fixed sections of the $q$-power are zero
and $\mu_{N_q}$ locally: on units use the separated
power factors, and near zero use $N(x)=N(x)^q$.
They form a finite field on each piece of the finite
partition given by their sums. Two such tables on
an overlap have identical readings by
\eqref{eq:mark-reading}. On a clopen where they differ,
Lemma~\ref{lem:field-separation} would identify distinct
scalars on the coefficient unit, forcing that clopen
to be empty. The degrees $n$ with $\ell\mid p^n-1$
are cofinal for divisibility. Restricting their tables
therefore gives descent of every sum, compatibly with
base change. Reduction to $k$ detects emptiness at
each finite depth by the coefficient filtration.

Let $\mathcal I$ index the first digits. A joint
assignment lies in $E\subset k^{\mathcal I}$ when
each of its finite prescriptions has nonzero product
idempotent. Finite stages of the reading algebra are
products of copies of $k$ indexed by the nonzero
pieces. Each piece has a nonzero refinement at every
later stage. Hence the algebra is $C(E,k)$. Every
marked field gives a nonzero test by the field comparison
of Section~\ref{sec:punctured-frob} applied to
$\overline{\F}_p$. The map $\rho:X\to E$ is
continuous and injective by the lemma, hence a closed
embedding. Enumerate the coordinates. On each cylinder
of shortest prefix missing $\rho(X)$ choose a constant
value in $\rho(X)$ extending the preceding prefix.
Together with the identity on $\rho(X)$ this defines
a continuous retraction, since every common prefix
with a field point is preserved. Pullback splits
restriction. The finite marking spaces have unbounded
sizes $\varphi(p^n-1)/n$, for instance by
$\varphi(N)\ge\sqrt{N/2}$. This proves the last assertion.
\end{proof}

\begin{example}[A named field that cannot extend]
At $p=5,\ell=2$ the mark $\zeta_4$ may name $2$ or $3$.
The two values of $(1-\zeta_4)^2$ are $1$ and $-1$.
On the first clopen, name the trivially valued
$\overline\F_5$ by the second marking. It preserves
all products and distances since distinct nonzero
marks have distance one. Theorem~\ref{thm:variable-tables}
gives polynomial tables with these constants and all
iterated roots over every bounded tuple. A ground
addition extending the named table on any cover would
give both readings at $\zeta_4$. This is impossible
even on the base of the first ring realization.
\end{example}

\section{Frobenius traces and integral obstructions}
\label{sec:mon-balance}

In a field the map $x\mapsto1-x$ permutes the affine
line. For $\xi\ne0,1$ the fractional linear transformation
$x\mapsto(1-x)/(1-x/\xi)$ permutes the projective line.
Counting the primary classes of their nonzero finite
values gives uniform lists. On the marked monoid we
obtain the corresponding counting identities from
two traces, with the contribution at infinity supplying
the extra value in the second list.

Let $q=p^n$, $N=q-1$, $m=\ell^{v_\ell(N)}>1$ and
$c=N/m$. For $i\ne0$ in $\Z/N$ write
$a_i=A_q(\zeta_N^i)$. A list determines a clopen
idempotent $e$ over $k$ and compatible idempotents $e_a$
over $\Lambda_a$. Indeed the coefficient triangle
$\Lambda_1\to\Lambda_a\to\Lambda_{a-1}$ gives the
triangle on unit endomorphisms by adjunction. The
connecting map on degree zero is a derivation into
$H^1(S;k)$: lift cycles in a flat associative cochain
model of integral endomorphisms, apply the product
rule and divide the differential by $\ell^{a-1}$
modulo $\ell$. This model computes the coefficient
changes since the scalar quotients are dualizable.
For an idempotent the obstruction is killed by
$1-2e$, a unit. The kernel in degree zero is
square-zero by the same coefficient ideal calculation.
Idempotent correction therefore gives unique lifts
compatible with all refinements.

\begin{theorem}[Balance at every coefficient depth]\label{thm:mon-balance}
Complete the value list by adjoining $0$. For each
$s\ne0$ in $\Z/N$ complete the list of differences
$a_i-a_{i-s}$, $i\ne0,s$, by adjoining $0,s\bmod m$.
For any bin in any completed list, of multiplicity $b$,
\[
                         (b-c)e_a=0
                       \quad\text{for every }a\ge1.
\]
Thus on a nonzero piece every multiplicity is $c$
modulo $\ell$. If $\Delta$ is the gcd of the integer
defects $b-c$, then $\Delta\ne0$ and $e\ne0$ imply
$e H^{-1}(S;k)\ne0$.
\end{theorem}
\begin{proof}
Set $R=\Lambda_a[\Z/m]$, write $t=[1]$ in its group
basis and $H_m=\sum_{j=0}^{m-1}t^j$. Associate to a
cyclic torsor the rank-one $R$-system for the character
$j\mapsto t^j$, using the transport convention in which
the multiplier at a fixed point is $t^j$. Inverting all
characters amounts to $t\mapsto t^{-1}$. Write $F(x)=x^q$
on $P$. It is an automorphism, with fixed sections
$0,\infty,\mu_N$. In local coordinates each is
attracting since distances are raised to the $q$th
power.

We detail the compact trace for the complement $V$
of two such sections and the systems $L$ used below.
They belong after forgetting $R$ to the thick category
of the unit by the regular representation calculation
of Lemma~\ref{lem:pointed-kummer}. Remove open balls
of radius $0<r<1$ about both missing points to get
a closed core $X$. Write $U$ for the strict exterior
of both closed balls. Then
\[
 F^{-1}X\subset U\subset X,\qquad
 C(V,L)\simeq C(X,L),\qquad C_c(U,L)\simeq C_c(V,L).
\]
For constants a closed annulus restricts isomorphically
on cochains to either bounding sphere by the two
closed-disc covers, first inside and then outside.
Exhaust the punctured collars by these annuli and
interleave open and closed radii. Gluing to the core
gives the ordinary comparisons for $X$ and $U$.
Duality gives the compact comparison. Exactness
extends the comparisons to the indicated systems
and their duals.

The two-term calculation below makes ordinary cochains
perfect over the relative group algebra $R$. To pass to
compact cochains take the pairing on $R$ given by the
coefficient of the identity in a product. Its Gram matrix in
the group basis is a permutation matrix, so it identifies
$R$ with
$\underline{\Hom}_{\Lambda_a}(R,\Lambda_a)$ as an $R$-module.
Scalar adjunction gives
\[
 \underline{\Hom}_R(Q,R)
   \simeq\underline{\Hom}_{\Lambda_a}(Q,\Lambda_a)
\]
for every $R$-module $Q$.
Over $\Lambda_a$ the compact complex for the unit is
$\fib(C(P)\to\one\oplus\one)$, hence dualizable. Thick
closure gives dualizability for the underlying compact
complex with coefficients $L$. Smooth duality identifies
its dual with $C(V,L^\vee)[2]$ by \eqref{eq:mon-kummer}.
The pairing is $R$-balanced, and the displayed scalar
adjunction identifies the two biduality maps after
forgetting $R$. Since forgetting detects equivalences
and the ordinary dual is perfect over $R$ by the calculation
below, the compact complex is also perfect over $R$.

Replace the ordinary factor by $C(X,L^\vee)[2]$.
The coevaluation is the diagonal class on $X\times V$ with
the identity of $L$ along the graph of $X\to V$. Indeed
contracting its compact second factor against an ordinary
dual class on $V$ gives the restriction of that class to
$X$ by the diagonal projection formula, proper base change
on $X$ and compact integration in the second variable.
This restriction is exactly the equivalence identifying
the ordinary factor. Pullback
by $F$ on the compact factor gives the graph $x=F(y)$
supported at $y\in F^{-1}X\subset U$.
Restrict the compact input to supports in $U$ via the
comparison above. Evaluation then restricts the first
factor to $U$ and integrates on the diagonal. Thus only
the fixed sections in $V$ contribute.

On a closed coordinate ball of radius $0<d<1$ about
a fixed section the image is in the concentric ball
of radius $d^q$. The diagonal misses the product of
the boundary sphere with the smaller ball. Projection
from the product with the smaller ball is an equivalence
on cochains relative to the boundary by disc
contractibility. The graph and the constant graph
at the centre are both sections, so pull back the
same relative class. The latter has degree one by
diagonal integration. The coefficient on the ball
is pulled back from its centre by the unit equivalence
there. Localization on the disjoint balls gives
\begin{equation}\label{eq:fixed-section-trace}
     \operatorname{Tr}_R(F^*\mid C_c(V,L))
                  =\sum_{x\in V^F}t^{j_x},
\end{equation}
where $j_x$ is the transport exponent.

First take $V=W$ and $L$ from $K_b$, $\ell^b=m$.
Restrict to $A$ and then compare with the ordinary
Kummer character on $G$ by Lemma~\ref{lem:outer-circle}.
There is an additional ground line with deck transport.
It has categorical dimension one over $R$ by descent
of the regular character and its dual. Its scalar
transport fixes any multiple of $H_m$.
The cochain comparison of \eqref{eq:mon-kummer}
with the character as coefficient follows by applying
the same classifying maps with inflated coefficients.
Modulo $\ell$ use the filtration by powers of $t-1$,
then filter by the powers of $\ell$ for general $a$.
Both comparisons are exact in the module, with the
regular action retained. The continuous resolution
therefore gives, up to the ground factor,
\[
        R\xrightarrow{t-1}R\quad\text{in degrees }0,1.
\]
Under $F$ the entries of the cochain map are $1$ and
$1+t+\cdots+t^{q-1}=1+cH_m$, by factoring $t^q-1$
before imposing $t^m=1$. For the inverse on the dual
system the second entry is $1-(c/q)H_m$, since
$H_m^2=mH_m$ and inversion preserves $H_m$. Its
alternating trace is $(c/q)H_m$. Compact duality
multiplies by the degree $q$ on the top projective
line from \eqref{eq:mon-kummer} and the two-disc
sequence. The even shift preserves the sign. Thus
\eqref{eq:fixed-section-trace} gives
\[
                 1+\sum_{i\ne0}t^{a_i}=cH_m
\]
on the chosen piece.

Next take $\xi=\zeta_N^s$ and $V=P-\{1,\xi\}$. The
contracted difference $K_b(x)-K_b(x/\xi)$ extends at
infinity since on $A$ the ground factors cancel and
the difference is the root torsor of $\xi$. Its
readings at zero and infinity are $0,s$.
On the punctured unit disc about $1$ the second
factor extends across the centre and is a ground
factor. Restriction to this punctured disc computes
ordinary cochains for both $W$ and $V$: adjoining
the full disc gives respectively $M$ and $P-\{\xi\}$,
both with unit cochains. Use the open-cover square
for constants and then the thick closure. The same
calculation therefore gives
\[
        1+t^s+\sum_{i\ne0,s}t^{a_i-a_{i-s}}=cH_m .
\]
Taking coordinates in the free group algebra gives
the stated equations. If $e H^{-1}(S;k)=0$, then
$\Lambda_{a-1}\xrightarrow{\ell}\Lambda_a\to k$
gives an injection on degree zero of successive
pieces. It sends $e_{a-1}$ to $\ell e_a$, so
$\ell^{a-1}e_a\ne0$ when $e\ne0$. Taking $a$ greater
than $v_\ell(\Delta)$ proves the last assertion.
\end{proof}

\begin{example}[Two finite tests]
For $q=8,\ell=7$, Frobenius and inversion give the
six entries
\[
                v,\ 2v,\ 4v-4,\ 4v,\ 2v-2,\ v-1 .
\]
Each nonzero residue must occur once by balance.
This leaves $v=3,4,5$. For $v=4$ the entries are
$4i$, so all five differences at $s=1$ equal four.
The remaining two lists are realized since there
are $\varphi(7)/3=2$ distinct field markings modulo
Frobenius and the readings separate them.

For $q=19,\ell=2$ consider the entries at $i=1,\ldots,17$
\[
                     11101111101011101 .
\]
Here is a short check. The zero indices are
$4,10,12,16$. Inversion pairs opposite indices by
$a_{18-i}=a_i-i+9\bmod2$. For distribution substitute
$d=2,3,6,9$ and $1\le i<18/d$ in
$a_{di}=\sum_{j=0}^{d-1}a_{i+18j/d}\bmod2$.
The completed value list has thirteen ones, and the
defects of the one-bin in the translated lists are
zero at odd $s$, $-8$ at $6,12$ and $-4$ at the
other even shifts, by counting the symmetric differences
of the zero sets with their translates and correcting
the two omitted indices. Thus both congruences hold
modulo two and $\Delta=4$. A field would give nine
ones by the bijection $x\mapsto1-x$ on the completed
list. In fact the depth-three comparison forces
$4e_3=0$. In the triangle
$k\xrightarrow{4}\Z/8\to\Z/4$ this puts $e$ in the
image of the connecting map from $H^{-1}(S;\Z/4)$.
\end{example}

\section{Tate generation and descent at a fixed marking}
\label{sec:mon-generation}

Lecture XIII of \cite{Gestalten} describes Tate generation
on monoid-motive fibres and announces $2$-affineness of
$\Mon$. We use its classifying property to construct a
retraction from the category of kernels of compact charts.
The retraction works with varying cyclotomic distances.
Computing the charts at fixed distances gives the generators
of the whole corresponding closed subobject.

\begin{theorem}[Compact charts and Tate generation]\label{thm:mon-generation}
Over ordinary coefficients $B$, $\Mon$ is $2$-affine.
The same holds for $S=Z_0$ and for any fixed fibre
$S=\{d(1,\zeta_p)=\rho\}$, $0\le\rho<1$, with $p$
invertible in $B$ on the latter. On each such fixed locus, for
$D$ the reduced projective cochain line,
\[
                 \OO(S)_1=\operatorname{Loc}\{D^j:j\in\Z\}.
\]
Here $\operatorname{Loc}$ denotes stable closure under
colimits and retracts. For $B=\Lambda_a$ the unit
generates on $S$ and on its closed subobjects for
$\ell\ne p$ on the $p$-fibres and for every $\ell$ on $Z_0$.
\end{theorem}
\begin{proof}
Let $S$ denote either $\Mon$ or one of the fixed loci.
Write $\mathcal T$ for the indicated localizing subcategory.
For a space over $Y$ write $C_Y$ for its relative cochains.
Lemma~\ref{lem:projective-trace} gives the invertible
line $D$ and the formulas
\[
 C_S(P)=\one\oplus D,\qquad
 C_S(\{N=r\})=\one\oplus D[1],\qquad
 C_{S,c}(\{d(x,a)<r\})=D.
\]
For the last formula remove the closed exterior and
evaluate at infinity. These calculations are relative
also for variable positive radii. Locally take a
compact positive radius interval and pull it to its
dyadic Cantor cover. Approximate the radius from
above by the maxima on successive finite clopen
partitions and from below by the minima. The inner
closed discs are the proper limit for the upper
approximations and the outer ones for the lower.
Proper continuity and descent give the formulas,
using \cite[Propositions 6.10 and 6.13]{Gestalten}
and \cite[Proposition 6.5]{Aoki}.

\emph{The compact charts.}
Use finite or countable products of bounded closed
discs, projective lines, finite sets and compact real
intervals. Impose closed conditions on real coordinates
and on distances between monomials with marked
coefficients, allowing the zero monomial. Use the
two closed unit discs in a projective coordinate.
More precisely take countable intersections of finite
unions of closed tests on finite lists of coordinates
with specified choices of charts. On the common sphere
one clears negative powers by the same norm-one
multiplier in both entries. The diagonal on opposite
charts has equation $xy=1$. Admit maps whose graphs
have such presentations with auxiliary coordinates
uniquely specified over the source, so that projection
to the source is an isomorphism. This includes continuous
functions of the real readings by their graphs.
Retaining intermediate coordinates gives composition.
Equating the target coordinates gives fibre products.
Take a small category of these presentations, including
finite disjoint lists and the isomorphisms of charts
given by these graphs. Its finite limits are the actual
ones. All arrows are proper by cancellation over $S$,
and graph injections are closed by
\cite[Propositions 6.13 and 8.7]{Gestalten}.

On a fixed cyclotomic locus we claim $C_S(X)\in\mathcal T$
for every such chart. Approximate each closed set in the compact
metrizable space of readings by decreasing finite
unions of closed boxes in finitely many coordinates.
Include each unused coordinate eventually. Proper
continuity and the finite closed-cover sequence reduce
the claim to intersections of finite boxes. Real
interval factors have unit cochains by
\cite[Proposition 9.1]{Gestalten}.

Project to the box of norms of the inputs. Separate
zero coordinates, compare the two monomial norms and
on equality at a positive value $R$ divide by one
monomial. Unequal norms give the larger norm as
distance. Equal norms give tests on $d(x^v,\xi)$
where $N(x^v)=1$, $v$ is an integral row, $\xi$ a
mark and the radius a constant divided by $R$.
Resolve lower bounds by localization for the excluded
strict upper bounds and their intersections. A weak
bound at one is automatic and a strict bound at one
gives a principal open disc. At zero use a singleton
or the empty set.

For a nonzero row of content $m$ write $x^v=z^m$ with $z$
the primitive monomial. Choose a marked $m$th root $\xi_0$
of $\xi$ and put
\[
 \Phi_m(t)=\prod_{i=0}^{m-1}\max(t,d(1,\zeta_m^i)),\qquad
 \delta=\min_{0\le i<m}d(z,\xi_0\zeta_m^i).
\]
The nearest-centre identity and the power relation give
$d(z^m,\xi)=\Phi_m(\delta)$. Indeed on the finite closed
cover specifying a nearest centre the remaining distances
are its intercentre distances floored at $\delta$.
The function $\Phi_m$ is strictly increasing and piecewise
monomial, since one factor is $t$. Its breakpoints are fixed
by \eqref{eq:root-radius}. On $Z_0$ it equals $t$ for
$t\le1$, and on $Z_p$ it equals $t^{p^{v_p(m)}}$ there.
Applying $\Phi_m^{-1}$ to an upper bound gives a union of
discs about the marked centres. Two such discs coincide
or are disjoint according as the centre distance satisfies
the same weak or strict cut or fails it. Retain one disc
per cluster. Test constant rows directly.
Choose a smallest disc, preferring a strict inequality
at a tie. Complete its primitive row to a unimodular
matrix. Monomial change of coordinates identifies the
products of spheres with radii transformed by this
matrix. In the remaining tests replace the first
new variable by its marked centre: the error belongs
to every remaining error subgroup since integral
powers on principal units do not increase distance
to one. The disc factor is now independent. Repeat
with one fewer variable.

All choices in this finite branching procedure use a
finite stratification of the norm box. On each positive
face the comparisons in logarithmic coordinates are
affine after separating the indicated cases. Refine
by their hyperplanes into relatively open convex
polyhedra and use successive open and closed cuts.
Each stratum gives a sum of products of spheres,
closed or open discs and points, with the variable
radii already treated. Relative compact supports are
therefore built from the pulled-back $D^j$ by the
projection formula and localization. A nonempty
stratum is an open cell in its affine span. The
compact cube relative to its boundary computes its
constant compact cochains as a shift of the unit.
Pushing the strata to $S$ proves the claim.

\emph{The relative kernels.}
For a chart $\pi_X:X\to S$ form the full subcategory
\[
 \mathcal D(X)=
 \operatorname{Loc}_{\OO(X)_1}
 \{g_*\one_Y\otimes\pi_X^*D^j:
                   g:Y\to X\text{ a chart map},\ j\in\Z\}.
\]
On a fixed locus the chart calculation gives
$\mathcal D(S)=\mathcal T$. Over $\Mon$ retain $\mathcal D(S)$
as defined by the charts. In both cases the coefficient
action factors through $\mathcal D(S)$ since $D(B)$ is
generated by its unit. Products of generators use fibre
products and add the twists.
Pullback uses base change and proper pushforward uses
composition. The right adjoints preserve colimits
by properness, so these assertions pass to the
localizing categories. The adjunctions, projection
formulas and base-change maps restrict. This gives
the lax symmetric monoidal functor on correspondences
by \cite[Theorem 2.2]{Aoki}, with every arrow proper
and only isomorphisms in the open class.

In the countable convention the displayed generators
are $\aleph_1$-compact: the units are, the twists are
invertible, and proper right adjoints are internal
morphisms in $1\mathrm{Pr}$. Colimits are inherited.
The retracts of countable colimit constructions from
the shifted generators give the $\aleph_1$-compact
objects, since their $\operatorname{Ind}_{\aleph_1}$
completion maps fully faithfully by compactness and
contains the generators. Hence the inclusions and
restricted operations preserve this size condition.

Write $T$ for the base of the kernel construction
of \cite[Propositions 9.3--9.5 and Remark 9.6]{Gestalten}
applied to $\mathcal D$, and $[X]$ for the corresponding
chart over $T$. Then $\OO([X])_1=\mathcal D(X)$ and
finite limits are preserved. The charts are static
by the diagonal test. Their maps are $0$-proper by
the restricted proper adjunctions and \cite[Remark 9.6]{Gestalten}.
In particular injections are closed and the chart
maps are $1$-affine by \cite[Propositions 8.7 and 8.1]{Gestalten}.

We construct $i:S\to T$ inducing the inclusion
$\mathcal D(S)\subset\OO(S)_1$. First $T$ is $2$-affine
by the argument of \cite[Proposition 9.9]{Gestalten}.
Indeed the slice kernel category over $X$ is generated
by charts $Y\to X$. Each is a retract of $Y\times_S X$
over $X$ by the graph $j$, using $j^*j_*=\mathrm{id}$.
Thus the base changes of the free generators generate
the slice. The comparison from modules over the
relative chart algebra is fully faithful on free entries
by adjunction and the projection formula. It extends
to their colimits by linearity of the right adjoint.
This proves the slice equivalence. By
\cite[Proposition 9.3]{Gestalten} each higher kernel
iteration then amounts to passage to modules.

Send a generator $[X]$ of the kernel category to the
actual relative chart object $B_X=(\OO(X)/\OO(S))_1$
in $\OO(S)_2$. On enriched morphisms take
\[
 \mathcal D(X\times_S Y)\hookrightarrow
 \OO(X\times_S Y)_1\simeq\Hom_{\OO(S)_2}(B_X,B_Y).
\]
The last identification uses self-duality of $B_X$
by the diagonal and proper base change. Composition is
pullback, tensor and proper pushforward in both categories.
The inclusions preserve the diagonal units and exterior
products. For the extension write
$\mathcal P=\operatorname{Fun}(\operatorname{Corr}(\mathcal C),1\mathrm{Pr})$
with Day convolution, so the kernel category is
$\operatorname{Mod}_{\mathcal D}(\mathcal P)$.
Apply \cite[Propositions 6.21 and 9.17]{Gestalten} to the
actual truncated proper charts and use transposition of
correspondences. This gives the functor on
$\operatorname{Corr}(\mathcal C)^{\mathrm{op}}$ with
values $B_X$. It is symmetric monoidal by the external
product isomorphism over $S$. The free presentable Day
construction of \cite[Lecture IX, pp.~78--80]{Gestalten}
extends it to $F^0:\mathcal P\to\OO(S)_2$.
The free generators have dualizable images $B_X$, hence
$\aleph_1$-compact images. The extension respects the
countable convention by closure under countable colimits
and retracts, including tensors with countably presented
objects of $1\mathrm{Pr}$. Its right adjoint on the unit
has value
\[
 (F^0)^R(\one)(X)=\Hom_{\OO(S)_2}(B_X,\one)=\OO(X)_1.
\]
Under this identification the map for a span
$X\leftarrow Z\to Y$ is precomposition with the transposed
kernel $B_Y\to B_X$. Convolution gives pullback to $Z$
followed by proper pushforward to $Y$. The lax tensor map
is external product, by tensoring the two kernels to the unit.
The full inclusions $\mathcal D(X)\subset\OO(X)_1$
preserve the countable compact objects as above. They
intertwine pullback and proper pushforward, so by
\cite[Theorem 2.2]{Aoki} they give a map of lax symmetric
monoidal functors on correspondences. Equivalently this is
a map of commutative Day
algebras $\mathcal D\to(F^0)^R(\one)$ and adjunction gives
an augmentation $F^0(\mathcal D)\to\one$. Define
\[
 F(N)=\one\otimes_{F^0(\mathcal D)}F^0(N).
\]
It is symmetric monoidal and preserves colimits by scalar
extension. On free modules it gives $B_X$; on the enriched
Homs it gives the displayed inclusions by the self-duality
and enriched Yoneda computation. The same construction on
slices commutes with pullback, as is checked on free
generators and then on colimits. On the
unit endomorphisms it is the full inclusion above
with $X=Y=S$. By $2$-affineness it defines $i$.
The chart algebras have multiplication and unit
given by diagonal and structure pullbacks, which
are preserved. The actual charts are $1$-affine by
their closed diagonals. Consequently pullback by
$i$ recovers the original charts and arrows.

\emph{Passage to limits and to the metric.}
For a tower of charts with actual chart limit $X$,
put $Y=\lim_j[X_j]$. Equality in $[X]$ is the
intersection of equalities at every stage: the
filtered colimit of the corresponding idempotent
algebras is the diagonal algebra. This can be checked
by the full colimit-preserving inclusion on $X^2$,
where it is proper continuity. Thus $h:[X]\to Y$
is a proper injection. Intersect the graphs of the
finite comparisons in $Y\times_T[X]$. Proper continuity
and base change give
\[
 h_*\one
   \simeq\operatorname*{colim}_i
      \operatorname{pr}_i^*([X]\to[X_i])_*\one
   \simeq\operatorname*{colim}_{i\le j}
      \operatorname{pr}_i^*([X_j]\to[X_i])_*\one .
\]
The second equality is checked on $X_i$ by the full
inclusion. For fixed $i$ the maps in $j$ are restriction
from $[X_j]$ to $[X_{j+1}]$ over $[X_i]$. Increasing $i$
up to $j$ imposes the next graph equation by base change.
These maps commute by the cartesian identifications.
The diagonal is cofinal and there every entry is the unit
with its unit map. Thus \cite[Proposition 8.7]{Gestalten}
gives $[X]\simeq Y$.

A finite closed chart cover stays a cover: the finite
alternating resolution of its unit is preserved by
fullness. More generally a finite index bound is
preserved since its tensor null relation is a map
in the full subcategory. This applies to the bounded
power maps of Section~\ref{sec:metric-line}. Disjoint
closed descent preserves finite constant sets, and
the tower calculation preserves light profinite sets.
The dyadic Cantor cover has finite index by
\cite[Proposition 6.5]{Aoki}. Its full comparison nerve
consists of closed profinite subspaces of finite
Cantor powers. Taking the quotient recovers the same
real interval over $T$ by \cite[Proposition 9.1]{Gestalten}.
The inverse images of closed subsets of finite cubes
and the graphs of continuous maps give the same
assertion for all the real tests used here.

Inside $[P]$ take the open complement of infinity.
The extended norm is defined on the two closed charts
with reciprocal readings and has the prescribed fibres
at zero and infinity. The bounded disc interiors exhaust
the line. On these pieces the multiplication, distances,
marks and inverse on annuli are chart maps. Their
identities persist by finite limits. The power covers
give divisibility. For completeness use sequences in a
bounded ball with tail diameters $\le2^{-j}$ after
step $j$. This parameter is a tower of finite closed
tests. Appending a limit coordinate at those distances
is another such tower. Forgetting the coordinate is
an isomorphism of actual charts by completeness and
separation, with inverse given by its graph. Hence
it is an isomorphism over $T$. For a Cauchy sequence
with modulus take the indicated subsequence and recover
the original limit by the triangle inequality. This
construction works with a variable modulus by reading
its finite entries for each finite tail comparison.
The relative unit maps of the closed discs and exteriors
with variable centres and bounded positive radii are
equivalences in the full chart categories. Proper base
change gives the relative disc conditions.

Finally the diagonal class and trace of
Lemma~\ref{lem:projective-trace} use only $\Delta_*\one$, the constant twists and
the projection away from the constants in $C_S(P)$.
The same diagonal proof applies directly to $P$:
the complement of a variable centre has unit cochains
by exterior exhaustion. Both adjunction triangles
hold in the full kernel categories and pass to $[P]$
by convolution. Thus $[P]$ is cohomologically smooth
with dualizing line pulled back from $D^{-1}$, and
its open line is smooth. The equations for a fixed
cyclotomic locus are preserved as real tests. For $S=\Mon$
let $i_p$ be the closed chart $d(1,\zeta_p)=1$. The extension
by zero of the unit of $U_p$ is
$\fib(\one\to i_{p,*}\one)$. Multiplication by $p$ is an
equivalence on this object in the original category. The
object and map belong to the full chart category, hence the
same equivalence holds over $T$. This gives precisely the
required scalar condition on the exceptional opens.

The resulting line classifies a map $r:T\to S$ over the
coefficient base. Pullback by $i$ recovers the universal
marked line, so $ri\simeq\mathrm{id}_S$. The comparison
of $S$ with its $2$-affinization is a retract of the same
comparison for $T$, hence an equivalence by
\cite[Proposition 6.2 and Definition 6.5]{Gestalten}.
On the lowest categories the composite
\[
              \OO(S)_1\xrightarrow{r^*}\mathcal D(S)
                         \xrightarrow{i^*}\OO(S)_1
\]
is the identity and the second arrow is inclusion. Thus the
charts generate, and on each fixed locus $\OO(S)_1=\mathcal T$.
At the indicated finite depths the proof of
Lemma~\ref{lem:outer-circle} uses only the separated
$\ell$-power markings and the disc formulas, so it also
applies to the mixed fibres and identifies $D$ with
$\one[-2]$.
A closed subobject is localization by an idempotent
algebra by \cite[Proposition 8.7]{Gestalten}, so the images of the same
generators generate there.
\end{proof}

\begin{theorem}[The index at one marking]\label{thm:mark-index}
Write $S_a=Z_p$ with $\Lambda_a$ coefficients,
$Y_a=\mathfrak R\times_{\Mon}S_a$ and $f_a:Y_a\to S_a$.
Let $E$ and $\rho:X\to E$ be as in
Theorem~\ref{thm:constant-descent}. There is a closed
locus $S_a^{\rm fld}$ cut out by requiring each pair
of first-digit lists at $q,q^\ell$ to come from one
field, for all $q=p^n$ with $\ell\mid q-1$.
For the identity marking $o\in X$ there are
identifications, compatible in $a$,
\[
   (Y_a\to S_a^{\rm fld})\simeq
   (X\times Y_{a,o}\longrightarrow X\times S_{a,o}).
\]
If $E\ne\rho(X)$, $e(f_a)=\infty$ at every depth.
If $E=\rho(X)$, $e(f_a)=e(f_{a,o})$ at every depth.
At depth one the index of the fixed-marking map is
one exactly when the augmentation
\begin{equation}\label{eq:fixed-marking-augmentation}
      R=\operatorname{End}_{\OO(S_{1,o})_1}(\one)
                                  \longrightarrow k
\end{equation}
is an equivalence of endomorphism complexes.
\end{theorem}
\begin{proof}
A finite partition by idempotents of the unit gives
a map to the corresponding finite set by the
complementary tensor localizations
\cite[Propositions 8.7--8.8]{Gestalten}. Passing to
the inverse limit gives a map $S_a\to E$ using the
unique lifts of the partitions and the light profinite
construction of Lecture~IX. A nonzero part has nonzero
unit. On $Y_a$ the map factors through $\rho(X)$
by the actual finite field tables.

The simultaneous pair tests characterize $\rho(X)$.
Indeed each list determines its table by
Lemma~\ref{lem:field-separation}. The pair condition
ensures compatibility at extension degree $\ell$.
For degree $j$ prime to $\ell$, multiplication by
$j$ on the first digit is invertible, so the smaller
table is the restriction of the larger one. Factor
arbitrary degrees and take common multiples. The
compatible union gives a single marked algebraic
closure. Consequently $S_a^{\rm fld}=S_a\times_E X$,
a countable intersection of clopens. If a pair test
fails on $E$, some finite nonzero piece is missed
by $Y_a$. The pushed unit is zero there by proper
base change. Its unit-fibre map is the identity of
a nonzero unit, proving infinite index.

Change the marking by $h\in H$. Changing both the
evaluation and the deck generator gives
\[
           c_{q,u}\longmapsto(h\bmod\ell)^{-1}c_{q,u^h}.
\]
Each coordinate uses a finite quotient, so the
action works for a variable profinite parameter.
The two maps to $X$ are equivariant. Choose a
continuous section $\sigma:X\to H$ taking $o$ to
the identity. Indeed in nested finite quotients of
$H$ separating its elements, lift each coset
representative, correcting by an element of
$\overline{\langle p\rangle}$ to agree with the
previous representative. Taking the inverse limit
gives the section. Now $(x,s)\mapsto\sigma(x)s$
and $t\mapsto(x(t),\sigma(x(t))^{-1}t)$ are inverse
on both spaces. Projection and inclusion at $o$
give the two index inequalities by proper base
change. The same section works at every depth.

For the fixed ring fibre take $T=[\mathcal M_{\rm arc}(\F_p)]_{\rm mot}$
with $k$ coefficients, and
$h_i:T_i=[\mathcal M_{\rm arc}(\F_{p^{i!}})]_{\rm mot}\to T$.
The fixed tables specify compatible maps of these finite
fields, carrying every nonzero constant to a norm-one
section. Conversely such maps give all the marks with
the reference addition. The ring classifying property
therefore identifies $h:Y_{1,o}\to T$ with the limit of
the $h_i$. These finite field charts are proper by
\cite[Proposition 10.19]{Aoki}. By proper continuity
$h_*\one=\operatorname{colim}_i h_{i,*}\one$ in $\OO(T)_1$.

By the finite-coefficient comparison of
Section~\ref{sec:punctured-frob}, the objects on the right
are the permutation modules
$\operatorname{Map}(\widehat\Z/i!\widehat\Z,k)$ for the
absolute Galois group of $\F_p$, with inflation transitions.
Their filtered colimit is the discrete module of locally
constant functions on $\widehat\Z$. It is coinduced from
the trivial subgroup. Coinduction here is exact, since
a locally constant function on a compact space has finite
image and its values lift through any surjection. Derived
adjunction thus gives $k$ for its derived invariants.
For $B_1=(f_{1,o})_{0,*}\one$ we get
\[
  \operatorname{RHom}_{S_{1,o}}(\one,B_1)
   \simeq\operatorname{RHom}_{Y_{1,o}}(\one,\one)
   \simeq\operatorname{RHom}_T(\one,h_*\one)\simeq k .
\]
The unit map on sections is therefore
\eqref{eq:fixed-marking-augmentation}. A splitting
makes $R$ a retract of $k$ containing the scalar unit,
hence equal to $k$. Conversely if the augmentation
is an equivalence the fibre has zero sections in all
degrees. It vanishes by Theorem~\ref{thm:mon-generation}
on the closed slice.
\end{proof}

\subsection{Integral descent from residue cohomology}

The preceding theorem separates the index of the fixed marking
from the occurrence of that marking. To bound the index integrally
one must compare the coefficient depths. The following argument
uses mapping spaces, which retain the compatible nullhomotopies.
Compare the arithmetic nilpotence estimates of
\cite[Theorems 7.9--7.10]{Chojecki}.

\begin{theorem}\label{thm:residue-descent}
Let $\mathcal C$ be a presentable $\Z$-linear stable symmetric
monoidal category, with tensor preserving colimits separately,
and $B$ a commutative algebra. Write $u:I=\fib(\one\to B)\to\one$.
If the rational index is at most $r$ and the indices after
$\Z/\ell^a$-extension are uniformly at most $s$, then
$e(B)\le r+2s$.

Keep the rational bound $e(B_{\Q})\le r$. Write
$\mathcal C_a=\mathcal C_{\Z/\ell^a}$,
$\Gamma_a=\operatorname{RHom}_{\mathcal C_a}(\one_a,-)$
and $R_a=\Gamma_a(\one_a)$. Assume that at each nonzero
residue category the unit is a compact generator and that
$H^0R_1=\F_\ell$, $H^iR_1=0$ outside $0\le i\le d$,
for a uniform $d$. At each such prime assume either
\begin{enumerate}
\item $\Gamma_1(B_1)$ has no negative cohomology and
its scalar unit is nonzero in degree zero, or
\item there are compatible augmentations
$R_a\to\Z/\ell^a$ and compatible $R_a$-module maps
$\Gamma_a(B_a)\to\Z/\ell^a$ extending these augmentations
along $R_a\to\Gamma_a(B_a)$.
\end{enumerate}
Then $e(B)\le r+d+1$.
\end{theorem}
\begin{proof}
Put $P=\prod_\ell\lim_a\one/\ell^a$ and
$L=\fib(\one\to P)$. Reduction modulo any prime $q$ commutes
with limits by stability, kills the other prime factors and
gives $P/q\simeq\one/q$. For the $q$-tower this follows by
reducing the multiplication triangles; the source transitions
become multiplication by $q$, hence zero on homotopy classes.
Their inverse limit is zero by the product formula for sequential
limits. Thus $L$ is rational.

The map $u^{\otimes s}$ tensored with a product of the
finite-depth objects is null by projection to its target
factors. The sequential limit is the fibre between two such
products, so $u^{\otimes2s}$ kills it: in a triangle, first
factor the map using the exponent killing the third term through
the first term, then kill the first by naturality. Projection
to the prime factors proves $P\otimes u^{\otimes2s}=0$.
Consequently $u^{\otimes2s}$ factors through $L$. The rational
hypothesis gives $L\otimes u^{\otimes r}=0$, which proves the
first assertion.

For the sharper bound suppose
$I_a\to J_a\to\one_a$ factors $u_a$ compatibly at all depths and
$\Map(J_1^{\otimes b},\one_1)$ is connected modulo the prime.
Use the coefficient triangle
$\F_\ell\to\Z/\ell^a\to\Z/\ell^{a-1}$, with the first
arrow multiplication by $\ell^{a-1}$ on representatives.
Scalar adjunction applied to $J_a^{\otimes b}$ gives the
mapping spaces at depths one and $a-1$ as outer terms.
Induction makes each middle space connected. The exact
homotopy sequence gives surjectivity on $\pi_1$ of each
transition to depth $a-1$. The inverse limit is connected
since its possible component obstruction is the Milnor
$\lim^1\pi_1$, which vanishes for this surjective tower.
By adjunction the composite to $\lim_a\one/\ell^a$ is
represented by the compatible maps from $I_a^{\otimes b}$
to $\one_a$. Their factorization through the compatible
$J_a^{\otimes b}$ places the resulting point in the component
of zero. A zero residue category has zero finite-depth
categories by the coefficient filtration. Taking the
product over the primes makes $I^{\otimes b}\to\one\to P$
null. Factoring through $L$ gives $e(B)\le r+b$.

By monoidal Morita theory the residue category is equivalent to
$\operatorname{Mod}_{R_1}$: the unit generates compactly, and the
sections adjunction is an equivalence on the free generator and
then on colimits. With cohomological grading the reduced bar
$\bar R_1=\cofib(\F_\ell\to R_1)$ starts in degree one.
If $J_1$ starts in degree one, the normalized two-sided tensor bar
has $j$th skeletal quotient
$(X\otimes\bar R_1^{\otimes j}\otimes Y)[j]$; the $j$ reduced
factors compensate the shift. It follows that
$J_1^{\otimes_{R_1}b}$ starts in degree $b$. Resolve it by the
free left-module bar, whose cells are free on generators
$(\bar R_1^{\otimes j}\otimes J_1^{\otimes_{R_1}b})[j]$
still in degrees at least $b$. Maps from each cell to $R_1$
have connected mapping space for $b>d$: after scalar adjunction,
splitting complexes over the field shows that degree-zero maps
are zero. The fibre of each restriction between skeleta is
such a connected mapping space. The homotopy sequence gives
connected spaces and surjectivity on $\pi_1$. The sequential
inverse limit is connected by the same Milnor argument.
This provides the compatible nullhomotopy.

In case one take $J_a=I_a$. The injection from $\F_\ell$ in
degree zero puts the residue fibre in degrees at least one.
In case two put $\Lambda_a=\Z/\ell^a$ and $k=\F_\ell$.
For $X\in\mathcal C_a$ tensor the ideal filtration of
$\Lambda_a$ over $\Lambda_a$ with $X$, using derived tensor
products. Its finitely many cofibres are restrictions of
$X\otimes_{\Lambda_a}k$. On such restrictions the sections
functor is $\Gamma_1$ by scalar adjunction, so it commutes
with filtered colimits of $X$. Finite exactness gives the
same for $\Gamma_a$, proving compactness at every depth.
The restricted residue unit is itself built under colimits
from $\one_a$ by a free resolution of $k$ over $\Lambda_a$.
The filtration and residue generation therefore prove
generation in $\mathcal C_a$.

The Morita equivalences now hold at every finite depth.
Sections commute with coefficient reduction, since the
projection formula for tensoring with scalar complexes
holds on the scalar unit and both sides preserve colimits.
In particular $R_a\otimes_{\Lambda_a}\Lambda_{a-1}\simeq
R_{a-1}$. In modules take $J_a=\fib(R_a\to\Lambda_a)$.
The maps in case two induce the compatible factorization
$I_a\to J_a\to R_a$. The augmentation is an isomorphism
in degree zero at depth one, so $J_1$ starts in degree one.
In both cases take $b=d+1$.
\end{proof}

\begin{corollary}[A uniform integral criterion]\label{cor:fixed-marking-bound}
Fix $p$. Suppose for every $\ell\ne p$ that all the
pair tests of Theorem~\ref{thm:mark-index} hold, that
the unit on $S_{1,o}$ is compact, and that
\[
             H^0R=k,\qquad H^iR=0\quad(i<0\text{ or }i>d)
\]
for a common $d$. Then
\[
                e_{Z_p,\Z}\le e_{Z_p,\Q}+d+1.
\]
\end{corollary}
\begin{proof}
At the fixed marking the residue unit compactly generates by
Theorem~\ref{thm:mon-generation}. The proof of
Theorem~\ref{thm:mark-index} identifies the residue sections of the
pushed algebra with $k$ and its scalar unit with the augmentation.
For each $\ell\ne p$ the connected mapping-space argument in
Theorem~\ref{thm:residue-descent}, case one, gives a compatible
nullhomotopy of the $(d+1)$st power of the unit-fibre map on
the fixed slice at every coefficient depth. Pull it back
along $X\times S_{a,o}\to S_{a,o}$. The comparison of
Theorem~\ref{thm:mark-index} identifies this with the unit-fibre
map on $Z_p$ at that depth and respects scalar reductions.
Thus these nullhomotopies give a null composite into each
$\ell$-completion of the unit on $Z_p$ itself. At $\ell=p$
the coefficient category is zero. Taking the product over
all coefficient primes and using the rational-fibre factorization
of Theorem~\ref{thm:residue-descent} on the entire $Z_p$ gives
the claimed bound.
\end{proof}

\begin{corollary}\label{cor:global-residue-bound}
Suppose the rational indices on $Z_0$ and all $Z_p$ are bounded
respectively by $r_0,r_*$. On $Z_0$ suppose the unit at
each nonzero residue prime is compact and its endomorphism
algebra has $H^0=\F_\ell$ and cohomology in degrees $[0,d_0]$.
For every $p$ and $\ell\ne p$ suppose the pair tests of
Theorem~\ref{thm:mark-index} hold, the residue unit on the
fixed-marking slice is compact, and its endomorphism algebra
has $H^0=\F_\ell$ and cohomology in degrees $[0,d_*]$.
The bounds $d_0,d_*$ are independent of both primes.
Then
\[
              e_{\Mon}\le r_0+d_0+1+r_*+d_*+1 .
\]
\end{corollary}
\begin{proof}
On the centre Tate generation gives residue generation.
Let $V$ be the chart with the trivially valued constants
$\overline\Q$ and a compatible cyclotomic system as in
Section~\ref{sec:punctured-frob}. The map $V\to Z_0$
lifts to the ring locus. Write $B_a$ for the pushed unit
on $Z_0$ at depth $a$. Pullback to $V$ followed by the
counit at the lift gives a map to $\one_{V,a}$. Taking
sections and then the field comparison gives
\[
 \Gamma_a(B_a)\longrightarrow
 \operatorname{End}_{V}(\one_{V,a})\longrightarrow
 \operatorname{End}_{D_{\rm mot}(\overline\Q,\Lambda_a)}(\one)
 \simeq\Lambda_a .
\]
These are $R_a$-linear maps with unit composites the
augmentations induced by the same chart. Pullback, the
counit and the comparison are compatible with scalar
reduction, and the last identification is inverse to the
scalar map. Thus case two of Theorem~\ref{thm:residue-descent}
gives
$e_{Z_0}\le r_0+d_0+1$. On each collapsed locus apply
Corollary~\ref{cor:fixed-marking-bound}, with the same bound
$d_*$ on the slices for all $\ell\ne p$.
The upper estimate of Corollary~\ref{cor:ground-index}
gives the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ground-summary}]
Corollary~\ref{cor:ground-index} gives the equivalence
of index bounds. By Theorem~\ref{thm:constant-descent}
two ring lifts over a common test have the same tables
on every finite subfield. These tables therefore descend.
By Theorem~\ref{thm:mark-index} simultaneous compatibility
at $q$ and $q^\ell$ identifies the field locus with a
product over the space of markings. Projection and the
section at one marking preserve the index in opposite
directions. On any nonzero piece failing the pair test
the fibre map is the identity. Finally
Theorem~\ref{thm:mon-generation} proves Tate generation
on the centre and on all the indicated fixed fibres.
\end{proof}

The two closed loci give different cohomological tests.
On the centre the classes of $1-u$ of
Section~\ref{sec:punctured-frob} are independent in
the indicated Kummer families and satisfy the Steinberg
relation of Proposition~\ref{prop:mon-steinberg}.
On $Z_p$ the degree-zero readings of
Section~\ref{sec:constant-field} separate the markings.
The trace equations of Theorem~\ref{thm:mon-balance}
constrain the simultaneous pieces, and
Proposition~\ref{prop:dyadic-pair} excludes the explicit
odd-order correction. Theorem~\ref{thm:mark-index} tests
index one at a fixed marking by a single augmentation.
For higher indices, Corollary~\ref{cor:global-residue-bound}
leaves three inputs to establish for this approach to
Conjecture~13.7. One must realize the simultaneous pairs,
bound the rational indices uniformly, and prove the stated
residue compactness and cohomology bounds on the centre
and the fixed-marking slices.

\appendix
\section{Simultaneous polynomial evaluations}\label{app:tables}
A map on the whole bounded chart assigns one value to each sum.
There is a weaker construction available on every marked line.
Over a proper cover of tuple space we can evaluate an entire
ring of expressions and solve all its monic equations. The last
example exhibits two such evaluations over the same tuple.

\begin{lemma}\label{lem:relative-field}
Let $M_0$ be an ordinary ultrametric monoid with zero,
with divisible group of nonzero elements, the markings,
separation and identities \eqref{eq:metric-power} of
Section~\ref{sec:metric-line}. Suppose a divisible
subgroup $H\subset M_0^\times$ containing the marked
torsion is embedded isometrically with its markings in
an algebraically closed nontrivially valued field $E$.
The full cyclotomic system is preserved: its $p$-primary
marking is trivial in characteristic $p$, injective in
mixed characteristic, and the separated case has residue
characteristic zero. Then $M_0$ embeds multiplicatively and isometrically in
a complete algebraically closed valued extension of $E$
over this embedding of $H$.
\end{lemma}
\begin{proof}
The power formula accounts for all torsion, so $M_0^\times/H$
is torsion-free: an element with a power in $H$ differs from
a root in $H$ by marked torsion. A finite set of classes generates a free group.
Choose basis representatives and express the given elements
as Laurent words over $H$. Tests involving the last generator
$y$ reduce by similarity to its norm and distances $d(y^a,b)$
with $a>0$ and $b$ an earlier word. Replace the earlier basis
by roots of a common multiple of the exponents. Then $b=c^a$
as a word, and the power identity reduces the tests to distances
from $y$ to the centres $\zeta_a^i c$ and zero.

For a closest centre $c_0$ put $\rho=d(y,c_0)$. Every listed
centre satisfies
\begin{equation}\label{eq:nearest-centre}
       d(y,c)=\max\{\rho,d(c_0,c)\}.
\end{equation}
Perturb $\rho$ in the dense group $|E^\times|$ to avoid all
intercentre distances. Realize the earlier words accurately
enough to preserve the strict comparisons. Every point on
the perturbed sphere about the image of $c_0$ realizes the
desired tests to the prescribed tolerance. This completes the induction. Take an ultrafilter on the
directed system of finite diagrams and increasing precisions
containing its tails. The bounded elements in the ultraproduct
of $E$, modulo those of limiting norm zero, form a real-valued
field: a nonzero limiting norm permits a bounded inverse.
The finite realizations embed $M_0$ isometrically and
multiplicatively into this field, fixing $H$ pointwise.
Roots of monic polynomials with bounded coefficients are
uniformly bounded, so the field is algebraically closed.
Its completion is also algebraically closed: approximate a
monic polynomial by monic polynomials of the same degree,
successively selecting a root within the degree-th root of
the error at the preceding root. The Cauchy root sequence
converges to a root.
\end{proof}

For the subgroup of marked roots such an $E$ always
exists by \eqref{eq:root-radius}. If the exceptional
prime is $p$ and $0<r=d(1,\zeta_p)<1$, take $\C_p$
with $|p|=r^{p-1}$, using $\Phi_p(1)=p$ for the
cyclotomic polynomial. For $r=0$ take a completed
algebraic closure of $\F_p((T))$. When every nonidentity
mark is separated take one of $\Q((T))$.

\subsection{Polynomial tables with prescribed constants}

Write $D_M=\{x:N(x)\le1\}$. A named field $K$ on $M/S$
means an isometric multiplicative system of sections with
the specified zero, unit and marked roots. We prescribe
its field law on those constants.

\begin{theorem}[Simultaneous evaluation and roots]\label{thm:variable-tables}
Over $D_M^n$ a proper cover carries simultaneous values of
all integral polynomials in compatible nonnegative rational
powers of the inputs. One may prescribe a named complete
algebraically closed nonarchimedean field $K$, separable
for its metric, and take coefficients in $K^\circ$.
The labelled values have a uniform completion in which
every monic polynomial of positive degree has a root.
All values, including iterated roots, are sections over the
same cover, with their products and mutual distances.
The root choices are indexed by presentations.

The index is at most $4(d+1)(6n+1)$, with $d=n$ for a
named field and $d=n+1$ for cyclotomic constants alone.
If a countable bounded tuple with its rational powers and
all distances between monomials with the prescribed coefficients
is given numerically on the base, the required index is at most two.
\end{theorem}
\begin{proof}
For a named field choose a countable dense algebraically
closed subfield $K_0$ containing the marks. Start with
$A_0=K_0^\circ[\Q_{\ge0}^n]$ with monomials $X^\alpha$,
using $\Z[\mu_\infty]$ in place of $K_0^\circ$ for
cyclotomic constants alone. For a countable tuple use
finite-support exponents. At each stage adjoin $Z_{f,z}$
for every monic $f$ of positive degree over the preceding
ring and every element $z$ of that ring, with relation
$f(Z_{f,z})=0$. Each finite enlargement is free on the
monomials of bounded powers in the new variables. The stages
embed in their countable union $A$. We seek values
$u_a\in D_M$ for $a\in A$ satisfying
\begin{equation}\label{eq:mon-table}
 \begin{split}
 u_0=0,\quad u_1=1,\quad u_{X^\alpha}=x^\alpha,\quad
    &u_c=c\quad\text{for the named constants and marks},\\
 u_{ab}=u_a u_b,\qquad
    &d(u_a,u_b)=N(u_{a-b}).
 \end{split}
\end{equation}
Here $a-b$ is computed in the index ring. In the
cyclotomic case the prescribed constants are $0,1$ and
the marked roots. To control roots under completion impose
also the closed inequalities
\begin{equation}\label{eq:root-choice}
          d(u_{Z_{f,z}},u_z)^{\deg f}\le N(u_{f(z)}).
\end{equation}
In a valued field a closest root satisfies this bound by
factoring $f(z)$ and taking the geometric mean. This is why
the trial value $z$ occurs in the index.

\emph{The space of distances.}
For proper covers over a common base, with pushed units
$B_i$ of indices $b_i$, the fibre product has index at most
$1+\sum_i(b_i-1)$. Indeed its algebra is $\bigotimes_i B_i$
by proper base change and the projection formula. Write
$J_i=\fib(\one\to B_i)$. The cofibre of
$J_i^{\otimes b_i}\to\one$ contains the unit as a retract
and has a filtration with $b_i$ quotients
$J_i^{\otimes j}\otimes B_i$, $0\le j<b_i$, by factoring
the map one tensor factor at a time. Tensor these filtered
objects with the sum filtration. Each grade is a module
over $\bigotimes_i B_i$, hence killed by tensoring with
its unit-fibre map, by the module retraction. In an exact
triangle the killing exponents add, by factoring through
the first term after killing the third. Passing to the
unit retract proves the bound.

Extract roots of all $n$ inputs at factorial degrees,
with transition by the intervening power. Each total
map is the fibre product of the $n$ coordinate covers
pulled back to $D_M^n$, hence has index at most $6n+1$
by the power bound in Section~\ref{sec:metric-line}.
Their proper limit has index at most $2(6n+1)$.
On this cover record all distances among the monomials
with rational nonnegative exponents, coefficients in
$K_0^\times$ or in the marked roots, and zero.
Each coordinate lies in a fixed compact interval by
the coefficient norms. In their countable product
impose the closed pseudoultrametric, similarity,
marking, power and monomial relations, including the
given distances between constants. This gives a
compact metrizable space $Z$ through which the
distance map factors.

At any numerical point of $Z$ quotient by zero distance,
identify zero-norm entries with zero and invert the others.
Similarity gives a well-defined metric on fractions by
clearing common denominators. Rational powers and the
divisible coefficients make the group divisible. Apply
Lemma~\ref{lem:relative-field} over $K_0^\times$ with
an algebraically closed nontrivially valued extension of
$K$, or over the marked torsion with the field just
constructed. Thus every such point is realized in a
valued field. All variables have norm at most one.
Evaluate $A$ in its valuation ring. At each stage choose
a closest root to the given trial element for every label.
Monicity keeps the roots integral and \eqref{eq:root-choice}
holds for all labels.

\emph{A uniform bound on the order of finite covers.}
At a numerical point the logarithms of all positive
distance coordinates span a rational vector space of
dimension at most $n$ modulo the rational span of
$\log|K_0^\times|$ in the named case. Indeed they are
values of differences of monomials in an extension
of transcendence degree at most $n$ over $K_0$.
Elements with rationally independent values modulo the
base value group are algebraically independent, since
the terms of a polynomial in them have distinct norms.
For the unnamed case use the prime field. Its value
group has rational rank at most one, so the absolute
bound is $n+1$.

Given a finite open cover of $Z$, choose finitely many
distance coordinates and a sufficiently fine rectangular
grid so that its closed boxes on $Z$ refine the cover.
This follows from a Lebesgue number for a product metric.
Choose the positive interior cuts in all these coordinates
with logarithms rationally independent, modulo the
countable span of the given coefficient logarithms in
the named case. Each cut avoids only a countable set
during the choice. At most $d$ coordinates of a point can
lie on interior cuts. By compactness choose disjoint
thin collars of the cuts in each axis so that at most
$d$ axes are in collars at any point of $Z$. Start with
mesh small enough that the boxes enlarged by these
collars still refine the original cover.

Number the intervals on each axis consecutively. Assign
their numbers off the collars and interpolate linearly
across each collar between the adjacent numbers. This
continuous map into the grid of box indices lands on
faces of dimension at most $d$. Triangulate each unit
cube by ordering the fractional coordinates, compatibly
on all faces. At least one barycentric coordinate is
$\ge1/(d+1)$ and at most $d+1$ are positive. Take for
each vertex the closed set where its coordinate is
$\ge1/(d+1)$. Each set lies in its enlarged box, so we
obtain a closed refinement of order at most $d+1$.
The same real inequalities pull back to the internal
parameter, since the forbidden finite intersections
are empty on $Z$.

\emph{Realization on a box.}
For a finite list of relations and a tolerance, fix one
reference point of $Z$ and the field evaluation above.
The nonzero reference monomials and their inverses form
a divisible subgroup containing all torsion. Modulo
this subgroup finitely many new nonzero outputs generate
a free abelian group. Write them as words in basis
representatives with monomial coefficients. Repeat the
induction of Lemma~\ref{lem:relative-field}, now going
from the reference field into the variable monoid.
The root of an old monomial is available through the
chosen rational powers and the constants. Where two
expressions agree only at the reference point, keep
both words and bound their mutual distance. The finitely
many denominators have positive lower bounds on a
neighbourhood. For the last generator choose a perturbed
radius $\rho'$ avoiding the intercentre distances.
Use the sphere $d(Y,C_0)=\rho'$ of
Section~\ref{sec:metric-line} in place of field addition.
The strict comparisons force the distances of
\eqref{eq:nearest-centre} within the required errors.
This works on a neighbourhood of the reference point
and uses a composite with split unit.

Use zero for zero reference outputs, retaining the prescribed
monomials and constants themselves. A monomial vanishing at the
reference point has arbitrarily small norm on a small neighbourhood.
Include all product and difference readings in \eqref{eq:mon-table}
and both sides of \eqref{eq:root-choice} in the finite tests.
Continuity gives each of the required inequalities with arbitrarily
small positive slack. Finitely many such neighbourhoods
cover $Z$. Take the preceding closed refinement.

\emph{The exact table.}
At stage $k$ impose the first $k$ conditions with closed
errors at most $1/k$ and bound each entry used by
$1+1/k$. These spaces are closed in finite products of
proper balls and the transition maps are proper.
Over each member the corresponding approximation receives
a map from the split cover just constructed. Its unit
therefore splits there. The closed-cover estimate bounds
each stage over the rational-power cover by $d+1$.
The inverse limit gives the exact equations and has
index at most $2(d+1)$. Composition gives the asserted
bound. For fixed countable readings the construction
starts with one reference diagram, so every finite
approximation has split unit already on the given base.

Equality of entries is equivalent to vanishing of the indexed
difference. This relation is a ring congruence, since it is
unchanged by translation and is preserved by multiplication.
On $A$ take the pseudonorm
\[
     \|a\|=\inf\{r\ge0:N(u_a)\le r\text{ on the cover}\}.
\]
It is ultrametric and submultiplicative by \eqref{eq:mon-table}.
The separated completion $\widehat A$ evaluates by uniform
limits in the complete line on this cover, and the equations
continue to hold after every pullback. It contains the prescribed
$K^\circ$ by density on a nonempty cover.

Let $f$ be monic of degree $h>0$ over $\widehat A$. Approximate
its coefficients by monic $f_i\in A[T]$ of degree $h$.
Starting at $z_0=0$, take $z_i=Z_{f_i,z_{i-1}}$, using any
stage containing all its indices. Then $f_i(z_i)=0$ and
for $i\ge2$,
\[
 \|z_i-z_{i-1}\|^h\le\|f_i(z_{i-1})\|
   =\|(f_i-f_{i-1})(z_{i-1})\|
   \le\max_{j<h}\|f_{i,j}-f_{i-1,j}\|.
\]
The last bound tends to zero. The ultrametric inequality
makes the sequence Cauchy, so its limit in $\widehat A$
is a root of $f$. This works for every presentation on
the one cover already constructed. At an ordinary fibre
the image is a domain by multiplicativity. Scaling the
variable to clear coefficient denominators shows that
its fraction field is algebraically closed.
\end{proof}

\begin{corollary}[Extension of a named field]\label{cor:named-extension}
Let $K\subset L$ be complete separable valued fields with
$K$ algebraically closed, including the case that $K$ is
trivially valued. An isometric multiplicative table of $K$
in the marked monoid extends to one of $L$ after a proper
cover of index at most two.
\end{corollary}
\begin{proof}
Choose countable dense subfields $K_0\subset L_0$, the first
algebraically closed and containing the marks. At each finite
stage the classes of the entries modulo $K_0^\times$
generate a free abelian group. Apply the nearest-centre
induction of Theorem~\ref{thm:variable-tables} with the
numerical readings specified by $L_0$. Roots of finitely
many independent basis representatives, when needed to
rewrite tests, may be chosen in an algebraic extension of
the reference field; the named coefficients stay fixed.
The split sphere covers realize the finite relations within
every positive tolerance. Each closed approximation has split
unit by factorization through such a cover. Their countable
proper limit has index at most two. Separation and completeness
extend the resulting exact table to $L$, fixing $K$ by density.
\end{proof}

\begin{example}[Two evaluations of the same tuple]
Take a nonempty base naming $K$ as above. Its value group
$\Gamma_K=-\log|K^\times|$ is countable, since each nonzero
value shell is open. Choose $0<r<1$ with $a=-\log r$ outside
$\Gamma_K$, and let $L$ be the completed algebraic closure
of $K(T)$ with Gauss norm $|T|=r$. This field is separable
as a metric space. Indeed a countable dense subfield of
$K(T)$ has algebraic closure dense in $L$, by approximating
monic polynomials and factoring their values at a given root.
The value group is $\Gamma_K\oplus\Q a$, since an algebraic
equation forces a tie of maximal terms and completion preserves
nonzero values.

Choose a mark $\zeta$ with $|1-\zeta|=1$ and a character
$\eta:\Gamma_L\to\mu_\infty(L)$ trivial on $\Gamma_K$ with
$\eta(a)=\zeta$, using divisibility. The map
$\phi(v)=v\eta(-\log|v|)$ extended by zero is a multiplicative
isometry fixing $K$. By Corollary~\ref{cor:named-extension}
one proper cover of index at most two carries $j:L\to M$.
Put $x=j(T)$, $y=j(1-T)$. Two tables on this cover are
\[
 u_f=j(f(T,1-T)),\qquad
 v_f=j\big(\phi^{-1}(f(\zeta T,1-T))\big).
\]
Take the $\phi$-images of the first rational-power choices
for the second tuple and use nearest roots in each field
presentation. The tables agree on the inputs, constants and
monomials, but
\[
              N(u_{1-X-Y})=0,\qquad N(v_{1-X-Y})=r .
\]
Thus on the overlap of the full table cover even this norm
fails the equalizer condition.
\end{example}

\section{Compatibility of individual lists}\label{app:lists}
The pair test of Theorem~\ref{thm:mark-index} can often be
checked one list at a time. An exceptional ambiguity at two
is detected in degree six.
\begin{proposition}[Compatibility of finite lists]\label{prop:compatible-lists}
A joint primary pattern realized separately at every
size in a divisibility-cofinal family of full lists
$A_q$ comes from one marking. Suppose instead that each
first-digit list $c_{q,-}$ of a joint pattern is realized.
For odd $\ell$ or $p\equiv1\bmod4$ one marking realizes
them all. If $\ell=2$ and $p\equiv3\bmod4$, the even degrees
have a common marking and the odd degrees use either that
marking throughout or its inverse throughout. In this case
compatibility at the pair $p^3,p^6$ suffices.
\end{proposition}
\begin{proof}
For full lists \eqref{eq:primary-inclusion} recovers
every smaller list from a common multiple. The sets
of markings satisfying the individual conditions are
closed in $X$ and have the finite intersection property.
Every finite marking extends to the algebraic closure
by lifting its power exponent in $H$. This proves
the first assertion. Any joint first-digit pattern
lifts to a joint primary pattern by compactness, since
each nonzero idempotent has a nonzero refinement on
adjoining any finite number of digits.

Here is the rigidity needed for the second assertion.
For fixed $p,\ell$ and sufficiently large $n$, compare
two field lists at $q=p^n$ agreeing on all non-$\ell$th
powers. Write $N=q-1$, $m=N/\ell$ and let $a$ be
the power relating the markings, $r\in[1,\ell-1]$
its residue modulo $\ell$. On $x^m\ne1$ in the
multiplicative group one has
\[
                     (1-x^a)^m=(1-x)^{rm}.
\]
Modulo $X^N-1$ the difference of these polynomials
is killed by $X^m-1$. Its coefficients are therefore
constant in each class modulo $m$.

For odd $\ell$ each nonzero class $j$, $0<j<m$, has
at most one occupied slot on the left and at most
$r$ on the right. For $r<\ell-1$ a common empty slot
forces equality on the class. For $r=\ell-1$ a
nonzero discrepancy would require every exponent
$j,j+m,\ldots,j+(\ell-2)m$ on the right. By factoring
the binomial digitwise in characteristic $p$, an
exponent occurs in $(1-X)^{N-m}$ precisely when
adding $m$ causes no carry. These $\ell-1$ successive
additions force every digit of $m$ to be at most
$(p-1)/(\ell-1)$. Thus every cyclic rotation of $m$
is at most $N/(\ell-1)$. Multiplication by $p$ modulo
$N$ rotates the digits and gives $(p\bmod\ell)m$,
forcing $p\equiv1\bmod\ell$. In this case the digits
of $m$ all equal $c=(p-1)/\ell$. Every nonzero class
occupied on the right must occur on the left, since
the last slot on the right is empty. Counting supports
would give
\[
          ((\ell-1)c+1)^n\le\ell\big((c+1)^n+1\big),
\]
impossible for large $n$. The only remaining class
is zero. Evaluation at $1$ kills its common coefficient
since $p\ne\ell$. Apply Lemma~\ref{lem:field-separation}.

For $\ell=2$ put $h=(p-1)/2$. The support of
$(1-X)^m$ is
\[
      B=\{\textstyle\sum_{i=0}^{n-1}e_i p^i:0\le e_i\le h\}.
\]
Let $B'$ be its image modulo $m$. Only $0,m$ coincide.
Reducing the identity modulo $X^m+1$ shows that
multiplication by $a$ preserves $B'$, since no terms
in a nonzero class collide and the zero class is fixed.
We determine the largest nontrivial intersection
$|B'\cap(B'+t)|$. Count first with multiplicities in
$B$ modulo $N$. A residue other than $m$ has one
representative in $[-m,m]$, with unique balanced
digits $-h\le d_i\le h$ by successive division by $p$.
The difference count divided by $|B|$ is
$\prod_i(1-|d_i|/(h+1))$. For $t\ne0$ modulo $m$
add the two counts at $w,w-m$ with $0<w<m$.
Their nonzero digit positions together cover all $n$
places: subtracting the two expansions gives the
digits $h$ of $m$, with incoming carry $0$ or $-1$,
neither congruent to $h$.

Write $\lambda=h/(h+1)$. At $\pm p^i$ one count gives
$\lambda$. At any other nonzero shift the sum is at
most $\lambda^2+\lambda^{n/2}$, since each lift
loses at least two unit digits or one digit of size
at least two, and one lift has at least $n/2$ nonzero
digits. Removing the extra copy of zero costs at most
two pairs. The gap persists for large $n$, and reversal
and rotation identify all the maxima. Thus
$a\equiv\pm p^i\bmod m$. On nonsquares the power
is $s x^{\pm p^i}$ with $s=\pm1$. The choice $s=-1$
would make $(1+X)^m$ and $(1-X)^m$ equal up to a
fixed sign modulo $X^m+1$. The nonzero coefficients
at $1$ and $1+p<m$ have opposite and equal signs
respectively. Hence $s=1$. A nonsquare generator
determines the power on the entire group. The negative
exponent works precisely for $q\equiv3\bmod4$ by
$1-x^{-1}=-(1-x)/x$.

Now compare a list at $q$ with the restriction of one
at $q^\ell$. They agree on the required arguments by
\eqref{eq:primary-transfer}. Prime-to-$\ell$ extension
degrees preserve compatibility by $c_{q^j,u}=j c_{q,u}$.
Enlarge a small degree first by an arbitrarily large
prime-to-$\ell$ factor. Factoring extension degrees
and taking common multiples proves compatibility
outside the stated exception. In the exceptional case
the even degrees are cofinal. Compare each large odd
degree with its double. Inversion changes the reading
on every nonidentity square by one by
\eqref{eq:primary-inversion}. Any two odd degrees
divide a common odd degree, so the choice of inversion
is the same throughout, allowing a coincident restriction
at the smallest degree. There is a nonidentity square in
$\F_{p^3}^\times$. Comparing its reading with the table
induced from $\F_{p^6}$ distinguishes the two choices.
\end{proof}

The exception is visible in the distribution equations.
For $p\equiv3\bmod4$, $\ell=2$, add $1/2$ to a genuine
$D_2(u)$ precisely on marks of odd order. The correction
respects inversion and $p$-power. An odd-order target
has an odd number of odd-order $d$th roots, namely the
odd part of $d$, and an even-order target has none.
This proves distribution. In even degree the correction
disappears on the first digit. In odd degree it changes
exactly the nonidentity squares, giving the inverse
marking. The even degrees determine the original marking,
so these first digits have no common field. Whether a
pattern occurs on the monoid locus is tested by its
joint idempotents.

\subsection{The odd-order correction}
The primary equations permit the preceding correction by
$1/2$. The pair trace detects it at higher coefficient
orders.
\begin{proposition}[A dyadic obstruction]\label{prop:dyadic-pair}
For $p\equiv3\bmod4$, $\ell=2$, the primary correction
by $1/2$ on odd-order marks following
Proposition~\ref{prop:compatible-lists} cannot occur
on a nonzero summand.
\end{proposition}
\begin{proof}
Write $N=mh$ with $h$ odd. For a solution of the pair
equations modulo two put
\[
 A(X,T)=\sum_{j\ne0}X^jT^{a_j}
       \quad\text{in }\F_2[X,T]/(X^N-1,T^m-1).
\]
Inverting both variables defines $*$. The pair equations
determine $AA^*$, including its constant $X$-coefficient
$N-1$. Inversion gives $A^*=T^{-N/2}\sigma(A)$,
where $\sigma(X)=XT$, $\sigma(T)=T^{-1}$.
Put $z=T-1$, so $z^m=0$. Substitute $X=\lambda Y$,
$Y^m=1$, for every nontrivial $h$th root $\lambda$
over $\overline\F_2$. The full geometric sum vanishes
at $T=1$ because $1-\lambda Y$ is invertible. Thus
the projected $A$ equals one modulo $z$.

In fact if two solutions agree modulo $w=2^r$ with
$2\le w<m$, their first possible difference
$(a'_j-a_j)/w\bmod2$ is constant on each odd class
modulo $m$. For the projected ratio $U=A'/A$ one has
$U\sigma(U)=1$ and
\[
 U=1+z^w B(Y)+z^{w+1}C(Y)+O(z^{w+2}),\qquad
 B(Y)=\sum_{j\ne0}\lambda^jY^j((a'_j-a_j)/w\bmod2).
\]
As $\sigma(z)=z/(1+z)$ and $w$ is even, the term of
degree $w+1<m$ in the product gives $YB'(Y)=0$.
All odd coefficients vanish. Fourier inversion on the
odd-order group proves the assertion.

Take $q=p^{2j}$ with $j$ odd tending to infinity.
Then $m=2^{v_2(p^2-1)}\ge8$ is fixed, by factoring
the geometric sum of odd length. For the proposed
correction of a field list the projected difference is
\[
 A'-A=z^{m/2}B_0(T),\qquad
 B_0(T)=\sum_{i\ne0,\,m\mid i}\lambda^iT^{a_i},
                  \qquad B_0(1)=1.
\]
The factor $z^{m/2}$ is fixed by $\sigma$ and squares
to zero. Equality of products forces
$A B_0(T^{-1})=\sigma(A)B_0(T)\bmod z^{m/2}$.
Write $b_1z+b_2z^2+O(z^3)$ for the coefficient of $Y^2$
in $A$. The quotient $B_0(T^{-1})/B_0(T)$ is one modulo
$z^2$. Thus comparison through order two gives
\[
 b_1z+b_2z^2 \equiv T^2(b_1\sigma(z)+b_2\sigma(z)^2)
                      \pmod {z^3}.
\]
Since $\sigma(z)\equiv z+z^2\bmod z^3$, this forces $b_1=0$.
For every nontrivial $\lambda$ we obtain
$\sum_{i\equiv2\bmod m}\lambda^i(a_i\bmod2)=0$.
Thus the field digit is constant on this class.

On the corresponding multiplicative coset the quadratic
character of $1-x$ has sum of absolute value at most
$\sqrt q$. Indeed expand the indicator in the $m$
characters trivial on the subgroup, with coefficients
of modulus $1/m$. The Jacobi sums for the trivial
and quadratic characters have modulus one by omitting
one point and by the substitution $(1-x)/x$.
For the others group the terms of the product of two
Gauss sums by the sum of their arguments to obtain
$G(\alpha)G(\beta)=J(\alpha,\beta)G(\alpha\beta)$.
For a nontrivial character the squared Gauss norm is
$q$ by additive orthogonality after fixing the ratio
of the arguments. This gives the bound, contradicting
constancy since $h=(q-1)/m>\sqrt q$ eventually.
\end{proof}

The obstruction uses the actual higher digits of the corrected
list. The single-pair test of Proposition~\ref{prop:compatible-lists}
decides the inverse ambiguity from first digits alone when all
individual lists are realized.

\end{document}